\documentclass[12pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{xcolor,graphicx,aliascnt,caption,needspace,tocloft}
\usepackage[numbers,sort&compress]{natbib}

\usepackage[colorlinks=true,allcolors=blue!65!black,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Entanglement cost with symmetric side channels},pdfauthor={Mark M. Wilde}}
\usepackage[capitalise,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\EXT}{EXT}
\newcommand{\cN}{\mathcal N}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\cS}{\mathcal S}
\newcommand{\ssr}{\mathrm{ss}}
\newcommand{\Ec}{E_C^{\ssr}}
\newcommand{\Ep}{E_{C,\mathrm{par}}^{\ssr}}
\newcommand{\Es}{E_{C,\mathrm{seq}}^{\ssr}}
\newcommand{\Dss}{E_D^{\ssr}}
\newcommand{\Qss}{Q_{\ssr}}
\newcommand{\Cost}[1]{E_C^{\ssr,#1}}
\newcommand{\Yield}[1]{E_D^{\ssr,#1}}
\newcommand{\Qyield}[1]{Q_{\ssr}^{#1}}
\newcommand{\Seq}[2]{E_{C,\mathrm{seq}}^{\ssr,#1,#2}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{|#1\rangle\!\langle#1|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\Ic}[2]{I(#1\rangle #2)}
\newcommand{\swap}{\mathsf{SWAP}}
\newcommand{\logtwo}{\log_2}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\begin{document}
\vspace*{.063\textheight}
\begin{center}
{\LARGE\bfseries Entanglement cost with symmetric side channels\par}
\vspace{1.35em}{\large Mark M. Wilde\par}
\vspace{.55em}{\small\itshape School of Electrical and Computer Engineering,\\
Cornell University, Ithaca, NY, USA\\
\href{mailto:wilde@cornell.edu}{wilde@cornell.edu}\par}
\end{center}
\vspace{2em}
\begin{abstract}
Suppose that Alice and Bob use a noisy quantum channel to generate
entanglement. Can they use that entanglement to simulate the original
channel? For some channels, the answer is no even with unlimited
classical communication. We allow free use of a symmetric side channel
from Alice to Bob, with no feedback. Such a channel gives Bob and the
environment the same state for every input. On its own, it cannot
reliably transmit even one qubit. Yet with this assistance, the answer
is yes in the limit of many parallel uses of any degradable channel. A
channel is degradable if Bob can process his output to reproduce the
state of the environment. We prove that its entanglement cost equals
its quantum capacity. For every degradable bipartite state, the
entanglement cost and the distillable entanglement both equal the
coherent information. Squashed entanglement is an achievable rate for
preparing any state or simulating any channel in parallel. For
dephasing and erasure channels, we also determine the cost when Bob
must deliver each output before Alice receives the next input. For a
pure state and a fixed supply of entanglement, we determine the minimum
normalized trace distance and the maximum probability of passing a
projection test for the target state. We derive the second-order cost
of preparing many copies. At rates below the entropy of entanglement,
we determine how fast the error approaches one half. We also give a
sharp bound on how much entanglement Alice and Bob can recover after
approximate preparation or simulation. Below the assisted distillation
rate, the optimal preparation error converges to one half. Below the
assisted quantum capacity, the same limit holds for the simulation
error, measured by half the diamond norm in parallel and by the optimal
adaptive distinguishing distance in sequence.
\end{abstract}
\clearpage
\begingroup\fontsize{10.6}{12.1}\selectfont\tableofcontents\endgroup
\clearpage
\lefthyphenmin=3\righthyphenmin=3
\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}
Suppose that Alice and Bob use a noisy quantum channel to generate
entanglement. Can they take the entanglement that they have generated
and use it to simulate the original channel? Even if they can exchange
as many classical messages as they wish, the answer in general is
no~\cite{HHH00,BBCW13,Wilde18}. For example, a binding entanglement
channel can distribute entanglement from which Alice and Bob cannot
distill any ebits~\cite{HHH00}. Simulating such a channel costs a
positive rate of entanglement because the channel can distribute an
entangled state~\cite{BBCW13}.

The discrepancy persists even for channels that are useful for quantum
communication. Consider a qubit that undergoes a phase flip with
probability $p\in[0,1]$. The dephasing channel is defined as
\begin{equation}\label{eq:phase-def}
 \mathcal Z_p(\rho)\coloneqq(1-p)\rho+pZ\rho Z,\qquad
 Z\coloneqq\proj{0}-\proj{1}.
\end{equation}
Let $h_2$ denote the binary entropy. With local operations and classical
communication, the distillable entanglement $E_D$ and the entanglement
cost $E_C$ of this channel satisfy~\cite[Eqs.~(65) and~(67)]{Wilde18}
\begin{equation}\label{eq:phase-unassisted}
 E_D(\mathcal Z_p)=1-h_2(p),\qquad
 E_C(\mathcal Z_p)=h_2\!\left(\tfrac12+\sqrt{p(1-p)}\right).
\end{equation}
At $p=1/4$, Alice and Bob can generate approximately $0.189$ ebits
per channel use. Simulating the channel costs them approximately $0.355$
ebits per use. Can a second channel with zero quantum capacity help
them make up the difference?

Suppose that Alice can communicate freely with Bob by means of
symmetric side channels~\cite{SSW08}. For every input, Bob and the
environment receive the same marginal state. For example, Alice can
arrange for her input to go to Bob or to the environment with equal
probability. Whoever does not receive the input receives an erasure
flag. Alice can also send a classical message to Bob by encoding it in
two identical copies of a basis state, one for each recipient. Bob
cannot tell Alice which transmissions succeeded, as we allow no feedback.

With this assistance alone, Alice and Bob cannot reliably generate
even one ebit. Indeed, the environment could play Bob's role equally
well. The known bound on sharing entanglement with two receivers
limits the squared fidelity with a Bell state to $3/4$~\cite{JV13}.
\Cref{cor:maxent-exact-error} gives the exact error for arbitrary
initial and target entanglement ranks. In spite of this limitation, the
assistance brings the simulation cost in our example down to $0.189$
ebits per use. Figure~\ref{fig:phase} illustrates this reduction.

\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{examples.pdf}
\caption{Entanglement cost of simulating a noisy quantum channel.
The solid blue curves give the costs with two-way classical
communication~\cite{Wilde18}. The dashed red curves give the costs
with free forward symmetric side channels and no feedback.
In (a), the qubit undergoes a phase flip with probability $p$.
The assisted cost is $1-h_2(p)$ ebits per use. Interchanging $p$ and
$1-p$ amounts to an output phase flip. In (b), the channel erases
a $d$-dimensional input with probability $p$. In units of $\logtwo d$
ebits per use, the two costs are $1-p$ and $\max\{1-2p,0\}$.
Both panels apply to parallel and sequential simulation.}
\label{fig:phase}
\end{figure}

Smith, Smolin, and Winter introduced symmetric side channels as an
assisting resource for quantum communication and entanglement
distillation~\cite{SSW08}. They proved that this assistance leaves the
quantum capacity of a degradable channel~\cite{DS05} unchanged.
A channel is degradable if Bob can process his output to reproduce the
environment's marginal channel. The dephasing channel is one example.
In general, witnessing positivity of the assisted capacity can require
a side channel of arbitrarily large dimension~\cite{IGAMS26}.

In this paper, we study the reverse tasks of state preparation and
channel simulation. We count the entanglement that Alice and Bob share
initially. Our formulation builds on the entanglement costs of
states~\cite{HHT01}, parallel channel simulation~\cite{BBCW13}, and
sequential channel simulation~\cite{Wilde18}. Related questions about
entanglement dilution and extendible operations arose
in~\cite{Wilde18,WWW}. We specify the physical channels available to
Alice and Bob and determine the cost for several classes of targets.

\subsection{Summary of results}
For which states and channels can Alice and Bob reverse the process
of distilling entanglement? A state $\rho_{AB}$ is
degradable~\cite{SSW08,LDS17} if Bob can reproduce the correlations of
a purifying system with Alice by processing his share of the state.
We show that, for every such state, the entanglement cost $\Ec$ equals
the known distillable entanglement $\Dss$ with symmetric assistance~\cite{SSW08,LDS17}.
For every degradable channel $\cN\colon A\to B$, the parallel cost
$\Ep$ equals both the assisted quantum capacity $\Qss$ and the
unassisted quantum capacity $Q$.

We express these rates in terms of coherent information~\cite{SN96}.
For a state, $\Ic{A}{B}_\rho$ is the entropy of Bob's share minus the
joint entropy. For a channel, $I_c(\cN)$ is the largest coherent
information between a purifying reference and Bob's output, optimized
over the input state. With the definitions in~\eqref{eq:coherent-info}
and~\eqref{eq:opt-info}, \cref{thm:state-cost,thm:channel-cost} give
\begin{align}
 \Ec(\rho_{AB})&=\Dss(\rho_{AB})=\Ic{A}{B}_\rho,\label{eq:intro-state}\\
 \Ep(\cN)&=\Qss(\cN)=Q(\cN)=I_c(\cN).\label{eq:intro-channel}
\end{align}

How does a symmetric side channel help? In quantum state merging,
Alice transfers a system to Bob at a cost that depends on the quantum
side information he already holds~\cite{HOW07}. Here Alice first uses
a symmetric side channel to give him this side information. For a
degradable target, we use the degrading channel to construct a symmetric
pair of systems. After merging, Bob can undo the construction locally.
For a general target, we instead split a purifying system into two
shares. Bob receives one of them, chosen with equal probability, and
Alice merges the desired output itself. Optimizing the split gives
the squashed entanglement of the state~\cite{CW04} or
channel~\cite{TGW14}. In both channel protocols, a single merging
procedure must work for inputs entangled across all uses.
We determine the entanglement cost of this merging task, in which
Bob has access to only part of the side information, and prove an
exponential strong converse for it (\cref{thm:partial}).

Our converse begins with a question about a single pure state.
Suppose that Alice and Bob share a maximally entangled state of
Schmidt rank $M$. If they keep the $M$ largest terms in the Schmidt
decomposition of the target and normalize, they can prepare the
resulting vector by teleportation. Suppose that this approximation
fails the projection test onto the target with probability $\delta$.
With symmetric assistance they can reduce the failure probability to
$\delta/2$, and we prove that no protocol can do better
(\cref{thm:pure-fidelity}).
Optimizing the trace distance requires another step. Alice changes
the weights in the superposition and randomizes the choice of the $M$
distinguished labels. This leads to the exact error, a second-order
expansion of the cost, and an exponent for convergence to one half
(\cref{thm:exact-trace,thm:pure-asymptotics}).

For a maximally entangled target, the same calculation gives the
optimal error for transmitting a quantum system. We use it to determine
how much the entanglement recovered from an approximate resource can
exceed the entanglement spent preparing it. Below either rate
in~\eqref{eq:intro-state} and~\eqref{eq:intro-channel}, the optimal
error converges to one half (\cref{cor:half-sharp}). Thus, allowing
any fixed error strictly between zero and one half leaves both costs
unchanged (\cref{cor:fixed}).

Section~\ref{sec:model} specifies the tasks.
Sections~\ref{sec:pure-finite} and~\ref{sec:half-error} give the
one-shot results and the converse. Sections~\ref{sec:states}
and~\ref{sec:channels} establish reversibility for degradable
targets. Section~\ref{sec:general-formation} treats general targets.
Section~\ref{sec:examples} returns to Figure~\ref{fig:phase} and
gives examples beyond degradability. We conclude in
Section~\ref{sec:conclusion}.\par
\section{Resources and tasks}\label{sec:model}
Alice and Bob begin with a specified amount of entanglement. We first explain how a verifier can detect simulation errors and then specify which resources the parties can use to reduce these errors.
\subsection{States, channels, and error conventions}
A verifier can keep a reference entangled with Alice's input and examine it jointly with Bob's output. We use normalized trace distance because it bounds the change in probability of every measurement outcome~\cite{WildeBook}.

We take all systems throughout to be finite dimensional. We write $d_A$ for the dimension of $A$ and $A^n$ for $n$ copies. The state $\rho^{\otimes n}$ consists of $n$ independent copies. The channel $\cN^{\otimes n}$ acts as $\cN$ on each input system, allowing arbitrary correlations among inputs. A state is a positive semidefinite operator with trace one. We write $\psi$ for the pure state $\proj{\psi}$ associated with the unit vector $\ket\psi$. For a bipartite pure state, we choose local orthonormal bases so that its Schmidt decomposition is
\begin{equation}\label{eq:schmidt}
 \ket\psi_{AB}=\sum_{i=1}^r\sqrt{\lambda_i}\ket i_A\ket i_B,\qquad
 \lambda_1\ge\cdots\ge\lambda_r>0,\qquad \sum_{i=1}^r\lambda_i=1.
\end{equation}
We call the nonzero eigenvalues $\lambda_i$ of $\psi_A$ the Schmidt
coefficients and $r$ the Schmidt rank~\cite{KLW}. Thus the amplitudes
in~\eqref{eq:schmidt} are the square roots of the Schmidt coefficients.
The maximally entangled state of Schmidt rank $M$ is defined as
\begin{equation}\label{eq:maximally-entangled-state}
 \ket{\Phi_M}_{A_0B_0}\coloneqq M^{-1/2}\sum_{j=1}^{M}\ket{j}_{A_0}\ket{j}_{B_0}.
\end{equation}
It contains $\logtwo M$ ebits. All logarithms in entropy expressions are binary. The entropy is defined as $H(A)_\rho\coloneqq-\Tr[\rho_A\logtwo\rho_A]$. The conditional entropy, coherent information~\cite{SN96}, and conditional mutual information are defined as
\begin{align}
 H(A|B)_\rho&\coloneqq H(AB)_\rho-H(B)_\rho,\label{eq:cond-entropy}\\
 \Ic{A}{B}_\rho&\coloneqq-H(A|B)_\rho,\label{eq:coherent-info}\\
 I(A;C|B)_\rho&\coloneqq H(A|B)_\rho-H(A|BC)_\rho.\label{eq:cmi}
\end{align}
We write $H(p)$ for Shannon entropy. Binary entropy is defined as $h_2(t)\coloneqq-t\logtwo t-(1-t)\logtwo(1-t)$ with $0\logtwo0=0$. The normalized trace distance, squared fidelity, and sine distance~\cite{Ras02,Ras03,GLN05,Ras06} of states are defined as
\begin{equation}\label{eq:errors}
 \tfrac12\norm{\rho-\sigma}_1,
 \quad F(\rho,\sigma)\coloneqq\norm{\sqrt\rho\sqrt\sigma}_1^2,
 \quad P(\rho,\sigma)\coloneqq\sqrt{1-F(\rho,\sigma)}.
\end{equation}
We call $1-F(\rho,\sigma)$ the infidelity. Here the trace norm is defined as $\norm{T}_1\coloneqq\Tr[\sqrt{T^\dagger T}]$. For a pure target $\sigma$, the infidelity is the probability that the projection test onto the target fails. The Fuchs--van de Graaf inequalities~\cite{FvdG} imply that
\begin{equation}\label{eq:fvdg}
 1-\sqrt{F(\rho,\sigma)}\le\tfrac12\norm{\rho-\sigma}_1
 \le P(\rho,\sigma)\le\sqrt{\norm{\rho-\sigma}_1}.
\end{equation}
The last inequality follows from the first by factoring $1-F$ as
$(1-\sqrt F)(1+\sqrt F)$ and using $1+\sqrt F\le2$.

A channel is a completely positive, trace-preserving map. For an isometry $U\colon A\to BE$, its output channel and complementary channel are $\cN=\Tr_E\circ\mathcal U$ and $\cN^c=\Tr_B\circ\mathcal U$, respectively, where $\mathcal U(\cdot)=U(\cdot)U^\dagger$. For an input state $\sigma_A$ with purification $\phi_{RA}$, set
$\omega_{RB}\coloneqq(\id_R\otimes\cN)(\phi_{RA})$.
The coherent information of $\sigma_A$ and $\cN$ and the coherent
information of $\cN$ are defined as~\cite{SN96}
\begin{align}
 I_c(\sigma_A,\cN)&\coloneqq\Ic{R}{B}_\omega
 =H(\cN(\sigma_A))-H(\cN^c(\sigma_A)),\label{eq:input-info}\\
 I_c(\cN)&\coloneqq\max_{\sigma_A}I_c(\sigma_A,\cN).\label{eq:opt-info}
\end{align}
The equality in~\eqref{eq:input-info} follows because $RBE$ is pure
after the isometry, so that $H(RB)=H(E)$. For $R\simeq A$, the normalized Choi state is defined as
\begin{equation}\label{eq:choi-definition}
 J_{\cN}\coloneqq(\id_R\otimes\cN)(\Phi_{RA}),\qquad\Phi_{RA}\coloneqq\Phi_{d_A}.
\end{equation}
The $i,j$ block of $J_\cN$ on $R$ is
$\cN(\ket i\!\bra j)/d_A$. The Choi state thus determines the channel
by linearity. We indicate the systems of a maximally entangled state in place of its rank when the dimensions are clear.

\subsection{Symmetric side channels and degradability}
A symmetric side channel gives Bob and the environment identical marginal channels from Alice. We use the following realization to keep track of which systems each party receives. Let $S\simeq S'$ have dimension $d$, and let $W_d\colon T_d\to SS'$ be an isometric identification of $T_d$ with $\Sym^2(S)$, the subspace of vectors invariant under exchange of $S$ and $S^{\prime}$. The symmetric side channel is defined as
\begin{equation}\label{eq:ss-channel}
 W_d\colon T_d\to SS',\quad \operatorname{ran}W_d=\Sym^2(S),\qquad \cS_d(\cdot)\coloneqq\Tr_{S'}[W_d(\cdot)W_d^\dagger].
\end{equation}
A sender may apply arbitrary local preprocessing before $\cS_d$. In particular, any isometry with range contained in $\Sym^2(S)$ can be implemented in this manner. Alice can also transmit classical information by encoding the symbols as $W_d^\dagger\ket x_S\ket x_{S'}$~\cite{SSW08}. Thus the assistance already includes forward classical communication.

More generally, Bob may be able to simulate the environment, or the environment may be able to simulate Bob. The respective conditions for degradability~\cite{DS05} and antidegradability~\cite{CG06} are
\begin{equation}\label{eq:channel-deg}
 \cN^c=\cD\circ\cN\quad\text{for some }\cD\colon B\to E,
 \qquad
 \cN=\cA\circ\cN^c\quad\text{for some }\cA\colon E\to B,
\end{equation}
where $\cD$ and $\cA$ are channels. A symmetric side channel has both properties. A state $\rho_{AB}$ is degradable~\cite{SSW08,LDS17} if, for a purification $\psi_{ABE}$, there is a channel $\cD\colon B\to E$ such that
\begin{equation}\label{eq:state-deg}
 (\id_A\otimes\cD)(\rho_{AB})=\psi_{AE}.
\end{equation}
These definitions are unaffected by the choice of purification or complementary channel, after allowing an isometric enlargement. For $B'\simeq B$, the set of states symmetrically extendible on Bob's system is defined as~\cite{Werner89,DPS02,DPS04}
\begin{equation}\label{eq:ext-two}
 \EXT_2(A:B)\coloneqq\{\rho_{AB}:\exists\text{ a state }\omega_{ABB'}\text{ with }\omega_{AB}=\omega_{AB'}=\rho_{AB}\}.
\end{equation}
We identify $B'$ with $B$ in this equality. Averaging the extension with its swap gives an invariant density operator. Its support may still contain antisymmetric vectors, a distinction that matters for implementing~\eqref{eq:ss-channel}.

\subsection{How much entanglement do Alice and Bob need?}
Suppose that Alice and Bob know which state they would like to prepare
or which channel they would like to simulate. They agree on an error
tolerance before they begin. What is the smallest maximally entangled
state that allows them to meet this tolerance? Following the approach
in~\cite{KLW}, we consider a single task first and then take limits
to define a rate.

An allowed protocol consists of local channels and finitely many uses
of forward symmetric side channels~\eqref{eq:ss-channel} of arbitrary
finite dimensions. Alice and Bob can introduce local auxiliary states
and discard systems. The designation $\ssr$ in a cost or yield indicates this forward
symmetric assistance. They start with $\Phi_M$ and no other shared
resource. The case $M=1$ means that they start in a product state.
Feedback is unavailable. We count the full $\logtwo M$ initial ebits, even
if they recover some of them at the end. All ranks and blocklengths
below are positive integers.

\paragraph{State preparation.}
Alice and Bob act on $\Phi_M$ with an allowed protocol $\Lambda$.
For a state $\rho_{AB}$ and $\eps\in[0,1]$, its one-shot entanglement
cost and asymptotic entanglement cost are defined as
\begin{align}
 \Cost{\eps}(\rho)&\coloneqq
 \inf\left\{\logtwo M:\exists\,\Lambda,\ 
 \tfrac12\norm{\Lambda(\Phi_M)-\rho}_1\le\eps\right\},\label{eq:cost-state-one}\\
 \Ec(\rho)&\coloneqq\lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \frac1n\Cost{\eps}(\rho^{\otimes n}).\label{eq:cost-state}
\end{align}
The infimum in~\eqref{eq:cost-state-one} is over feasible ranks.
An exact protocol always exists because Alice can prepare $\rho$ locally
and teleport Bob's share~\cite{Teleport93}.

\paragraph{Parallel simulation.}
Alice receives all $n$ inputs at once. The ideal channel
$\cN^{\otimes n}$ acts on these inputs even if they are entangled
with one another and a reference $R$. For an allowed simulator
$\widehat\cN_n$ starting with $\Phi_M$, the error is defined as
\begin{equation}\label{eq:diamond-error}
 \eps_n^{\mathrm{par}}\coloneqq\tfrac12\norm{\widehat\cN_n-\cN^{\otimes n}}_\diamond
 =\max_{\phi_{RA^n}}\tfrac12
 \norm{(\id_R\otimes(\widehat\cN_n-\cN^{\otimes n}))(\phi_{RA^n})}_1 .
\end{equation}
Pure inputs with $R\simeq A^n$ suffice~\cite{KLW}.
For a single channel $\cN$ and $\eps\in[0,1]$, the one-shot cost is defined as
\begin{equation}\label{eq:cost-channel-one}
 \Cost{\eps}(\cN)\coloneqq\inf\left\{\logtwo M:
 \exists\,\widehat\cN_1,\ \tfrac12\norm{\widehat\cN_1-\cN}_\diamond\le\eps\right\}.
\end{equation}
Applying this definition to $\cN^{\otimes n}$ gives the total
cost of $n$ parallel uses~\cite{BBCW13} with our assistance.

\paragraph{Sequential simulation.}
What changes if Bob must return each output before Alice receives
the next input? A verifier can choose future inputs in light of
earlier outputs~\cite{Wilde18}. A test $\mathcal T$ prepares the first
input and a memory. For uses $1$ through $n-1$, it maps the
output and memory to the next input and an updated memory. The final
output and memory are in state $\omega_{\mathcal T,\mathcal S}$ for
an allowed sequential simulator $\mathcal S$ starting with $\Phi_M$,
and in state $\omega_{\mathcal T,\cN}$ for $n$ ideal uses.
The error and total cost for $\eps\in[0,1]$ are defined as
\begin{align}
 \eps_n^{\mathrm{seq}}&\coloneqq\sup_{\mathcal T}
 \tfrac12\norm{\omega_{\mathcal T,\mathcal S}-\omega_{\mathcal T,\cN}}_1,
 \label{eq:adaptive}\\
 \Seq{n}{\eps}(\cN)&\coloneqq\inf\{\logtwo M:\exists\,\mathcal S,\
 \eps_n^{\mathrm{seq}}\le\eps\}.\label{eq:seq-one}
\end{align}
The supremum permits arbitrary finite memories. The verifier controls
the test. The simulator has no separate feedback link.

The parallel and sequential costs per use are defined as
\begin{equation}\label{eq:cost-channel}
 \Ep(\cN)\coloneqq\lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \frac{\Cost{\eps}(\cN^{\otimes n})}{n},\qquad
 \Es(\cN)\coloneqq\lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \frac{\Seq{n}{\eps}(\cN)}{n}.
\end{equation}
Alice can store all the inputs and supply them in order, while Bob
stores the outputs. Every parallel test can thus be performed
sequentially. The induced parallel error is at most the sequential
error, so that
\begin{equation}\label{eq:sequential-ge}
 \Cost{\eps}(\cN^{\otimes n})\le\Seq{n}{\eps}(\cN),\qquad
 \Ep(\cN)\le\Es(\cN).
\end{equation}

\subsection{How much entanglement can Alice and Bob recover?}
To lower bound a cost, we will follow preparation by distillation or
simulation by quantum communication. This requires a definition of
the reverse task at the same blocklength. In either reverse task,
Alice and Bob have forward symmetric assistance and no additional
shared entanglement~\cite{SSW08,BO13}.

For a state $\rho_{AB}$ and $\eps\in[0,1]$, the one-shot distillable
entanglement is defined as
\begin{equation}\label{eq:yield-one}
 \Yield{\eps}(\rho)\coloneqq\sup\{\logtwo K:\exists\,\Lambda,\
 F(\Lambda(\rho),\Phi_K)\ge1-\eps\}.
\end{equation}
Here $\Lambda$ ranges over allowed protocols acting on $\rho$. For
a channel, Alice would like to transmit a system $L$ of dimension $K$
to Bob, preserving its entanglement with a reference $R$. For an
implemented channel $\mathcal M$ from $L$ to an isomorphic system,
the communication error is defined as
\begin{equation}\label{eq:comm-error}
 e(\mathcal M)\coloneqq\max_{\phi_{RL}}\left[1-
 F\big((\id_R\otimes\mathcal M)(\phi_{RL}),\phi_{RL}\big)\right].
\end{equation}
We maximize over pure states with $R\simeq L$. Purification, the
Schmidt decomposition, and monotonicity of fidelity under partial
trace imply that a larger reference or a mixed input cannot increase
the error.

For a channel $\mathcal P\colon A'\to B'$, its unassisted one-shot
quantum capacity and its asymptotic quantum capacity are defined
as~\cite{KLW}
\begin{align}
 Q^\eps(\mathcal P)&\coloneqq\sup\{\logtwo K:\exists\,\mathcal E,\mathcal D,\
 e(\mathcal D\circ\mathcal P\circ\mathcal E)\le\eps\},\label{eq:unassisted-one}\\
 Q(\mathcal P)&\coloneqq\lim_{\eps\downarrow0}\liminf_{n\to\infty}
 \frac1nQ^\eps(\mathcal P^{\otimes n}).\label{eq:unassisted}
\end{align}
The encoder $\mathcal E\colon L\to A'$ and decoder
$\mathcal D\colon B'\to L$ are channels. With assistance, Alice can
encode the logical system jointly into the noisy channel and a
symmetric side channel. Bob decodes their outputs jointly. The
one-shot assisted quantum capacity is defined as
\begin{equation}\label{eq:cap-one}
 \Qyield{\eps}(\cN)\coloneqq\sup_{d\ge1}Q^\eps(\cN\otimes\cS_d).
\end{equation}
The supremum is over integers. Without feedback, Alice can prepare all
her channel inputs before Bob decodes. Appendix~\ref{app:normal}
explains why a single sufficiently large side channel suffices for
every finite protocol for parallel communication.

Equivalently, Alice and Bob can aim to generate $\Phi_K$ with
infidelity at most $\eps$. A code for transmission does this by
sending one share of $\Phi_K$. Conversely, the parties can teleport
through the generated state. For each pure input with reference,
teleportation is a channel on the resource state that maps $\Phi_K$
to the ideal output. Monotonicity of fidelity thus bounds the
communication error by $\eps$. The classical teleportation outcome
can be sent through a side channel.

The assisted distillable entanglement and quantum capacity are defined as
\begin{equation}\label{eq:distill-rates}
 \Dss(\rho)\coloneqq\lim_{\eps\downarrow0}\liminf_{n\to\infty}
 \frac{\Yield{\eps}(\rho^{\otimes n})}{n},\qquad
 \Qss(\cN)\coloneqq\lim_{\eps\downarrow0}\liminf_{n\to\infty}
 \frac{\Qyield{\eps}(\cN^{\otimes n})}{n}.
\end{equation}
These limits and those in~\eqref{eq:cost-state} and~\eqref{eq:cost-channel}
have the usual interpretation in terms of protocols with vanishing
error. For example, fix a rate strictly below $\Dss(\rho)$. For each
integer $j\ge1$, the rate is achievable with error at most $1/j$ for
all $n$ beyond some $n_j$, by the definition of the limit inferior.
Choose the $n_j$ strictly increasing and use tolerance $1/j$ for
$n_j\le n<n_{j+1}$. Conversely, a sequence with vanishing error
eventually meets every fixed positive tolerance. The same argument
applies to the capacities and, with rates strictly above the cost and
a limit superior, to the costs.

\subsection{Why exclude classical feedback?}
A single message in the reverse direction can change the cost dramatically. For example, Bob could use one message to identify every position in which he received a qubit through an erasure channel.

\begin{proposition}[Classical feedback]\label{prop:backward}
Enlarge the protocol classes in~\eqref{eq:cost-state} and~\eqref{eq:cost-channel}
to allow classical communication in both directions, retaining free
forward symmetric side channels~\eqref{eq:ss-channel}. The resulting costs
vanish for every finite-dimensional state and channel.
\end{proposition}
\begin{proof}
Alice can implement a half-erasure channel by encoding a state vector $\ket v$ as
\begin{equation}\label{eq:half-erase-encoding}
 \ket v\longmapsto (\ket v\ket e+\ket e\ket v)/\sqrt2,
\end{equation}
where $\ket e$ is an orthogonal flag, and discarding the environment through~\eqref{eq:ss-channel}. She sends halves of local Bell pairs by this procedure. Bob measures which positions contain a flag and tells Alice which positions succeeded. Each success yields one ebit. For every fixed demand, the probability of meeting it tends to one with the number of independent trials. The parties can do this before receiving any inputs and then teleport all desired outputs. The error is bounded by the probability of obtaining too few pairs, which they can make arbitrarily small at each blocklength.
\end{proof}

\subsection{What can Alice and Bob prepare for free?}
Suppose instead that Alice and Bob begin in a product state and
have no feedback. If Alice can prepare a state for Bob, she could give a second
receiver the same marginal. This observation also applies to channels.

\begin{proposition}[Exact preparation without ebits]\label{thm:free}
With local operations and forward
symmetric side channels~\eqref{eq:ss-channel}, a state $\rho_{AB}$
can be prepared exactly without entanglement supplied initially if
and only if $\rho_{AB}\in\EXT_2(A:B)$ in~\eqref{eq:ext-two}.
A channel $\cN\colon A\to B$ can be simulated exactly with the same
resources if and only if it is antidegradable as in~\eqref{eq:channel-deg}.
\end{proposition}
\begin{proof}
Give a second receiver every side channel's environment. This includes
a copy of every classical message. With no initial entanglement or feedback,
he can run a copy of Bob's operations. Both receivers have identical
marginals, also jointly with any reference. For a channel, we thus obtain a quantum broadcast channel~\cite{YHD11}
$\mathcal P\colon A\to BB'$ satisfying
\begin{equation}\label{eq:broadcast}
 \Tr_{B'}\circ\mathcal P=\Tr_B\circ\mathcal P=\cN .
\end{equation}
Both receivers obtain the output of $\cN$ marginally. This does
not require broadcasting arbitrary input states~\cite{Barnum96}.
In an isometric extension $A\to BB'F$ of $\mathcal P$, the complement
of the channel to $B$ has output $B'F$. Discarding $F$ thus
antidegrades $\cN$~\cite{ML09,HM17}.

For the converse, first obtain two systems $B,B'$ with equal marginals.
For a state, Alice can prepare an extension in~\eqref{eq:ext-two} locally.
For a channel, she applies its dilation and then the antidegrading
channel from~\eqref{eq:channel-deg} to $E$. This gives the broadcast
channel $(\id_B\otimes\cA)\circ\mathcal U$ with both marginals equal
to $\cN$, as in the simulation of Brand\~ao and Oppenheim~\cite[Theorem~1]{BO13}.

To send one share through~\eqref{eq:ss-channel}, we use an isometry
from the proof of~\cite[Lemma~1]{SSW08}. For two systems $E,F$, let
$S,S'$ be copies of $E\oplus F$. The isometry $J\colon EF\to SS'$
is defined on product vectors $\ket u\in E$, $\ket v\in F$ as
\begin{equation}\label{eq:squashed-symmetric-vector}
 J(\ket u\ket v)\coloneqq
 \frac{\ket u_S\ket v_{S'}+\ket v_S\ket u_{S'}}{\sqrt2}.
\end{equation}
The two orderings preserve inner products and have orthogonal ranges.
Their superposition is symmetric. For $E=B$ and $F=B'$, Alice
uses $W_{d_S}^\dagger J$ as the local encoding into~\eqref{eq:ss-channel}.
Tracing out $S'$ removes the cross terms because the two summands
of $S'$ are orthogonal. Bob identifies the two copies of $B$ and
forgets the summand label. This gives the average of the two equal
marginals, also in the presence of a reference.
\end{proof}
A vanishing asymptotic cost allows a sublinear supply of ebits.
\Cref{thm:free} concerns exact implementation without even one initial ebit.
\section{One-shot entanglement conversion}\label{sec:pure-finite}
How accurately can Alice and Bob prepare a pure state given a
fixed number of ebits? We answer this question for every pure state.
For a maximally entangled state, we then show how the answer gives
the minimum error in simulating a noiseless quantum channel.
We use this connection to determine both the cost and the yield
of a noiseless quantum channel.

\subsection{Preparing a pure state}
We begin by recalling what Alice and Bob can accomplish by local
operations and classical communication. Let $\psi_{AB}$ have the Schmidt
decomposition in~\eqref{eq:schmidt}, with $\lambda_1\ge\cdots\ge\lambda_r>0$.
Suppose that Alice and Bob share the maximally entangled state
$\Phi_M$ in~\eqref{eq:maximally-entangled-state}. Alice keeps the first
$\min\{M,r\}$ terms of the Schmidt decomposition, normalizes the resulting
vector, and prepares this state locally. She can teleport Bob's share
to him because it has support of dimension at most $M$~\cite{Teleport93}.
The squared fidelity in~\eqref{eq:errors} of the resulting state with
$\psi_{AB}$ is the sum of the retained eigenvalues of $\psi_B$, defined as
\begin{equation}\label{eq:pure-schmidt-mass}
 p_M(\psi)\coloneqq\sum_{i=1}^{\min\{M,r\}}\lambda_i.
\end{equation}

To see that this procedure is optimal, condition on all local Kraus
indices in any such protocol. Each pair of local operators maps the
$M$ product vectors in $\ket{\Phi_M}$ to at most $M$ product vectors.
Thus each normalized conditional output $\ket\phi$ has Schmidt rank
at most $M$. Let $\Pi_B$ project onto the support of $\phi_B$. Since
$(I_A\otimes\Pi_B)\ket\phi=\ket\phi$, Cauchy--Schwarz gives
\begin{align}
 |\langle\phi|\psi\rangle|^2
 &=|\bra\phi(I_A\otimes\Pi_B)\ket\psi|^2\\
 &\le\norm{(I_A\otimes\Pi_B)\ket\psi}^2
 =\Tr[\Pi_B\psi_B]=\sum_{i=1}^r\lambda_i w_i ,
\end{align}
where $w_i\coloneqq\bra i\Pi_B\ket i$ satisfies $0\le w_i\le1$ and
$\sum_i w_i\le\Tr[\Pi_B]\le M$. If $M<r$, set $t\coloneqq\lambda_M$.
The first $M$ coefficients exceed or equal $t$, and all others are at
most $t$. Thus
\begin{equation}\label{eq:schmidt-cutoff}
 \sum_i\lambda_i w_i
 \le\sum_{i=1}^M(\lambda_i-t)w_i+t\sum_i w_i
 \le\sum_{i=1}^M(\lambda_i-t)+Mt=p_M(\psi).
\end{equation}
If $M\ge r$, the bound is one. Averaging over the Kraus indices gives
the claim because the squared fidelity with a pure state is linear
in the other state.

What changes if Alice can also use symmetric side channels? The
largest achievable squared fidelity is defined as
\begin{equation}\label{eq:pure-opt-fidelity}
 F_M^{\ssr}(\psi)\coloneqq\sup_\Lambda\bra\psi\Lambda(\Phi_M)\ket\psi ,
\end{equation}
where the supremum is over finite protocols with local operations
and forward symmetric side channels~\eqref{eq:ss-channel}.
The following theorem implies that Alice and Bob can recover exactly
half of the squared fidelity lost by truncating the Schmidt decomposition.

\begin{theorem}[Pure-state preparation]\label{thm:pure-fidelity}
Let $\psi_{AB}$ be a pure state with Schmidt decomposition~\eqref{eq:schmidt},
and let $M$ be a positive integer. Starting with the maximally entangled
state $\Phi_M$ in~\eqref{eq:maximally-entangled-state}, the optimal squared
fidelity~\eqref{eq:pure-opt-fidelity} achievable by local operations and
forward symmetric side channels~\eqref{eq:ss-channel} is
\begin{equation}\label{eq:pure-fidelity-exact}
 F_M^{\ssr}(\psi)=\frac{1+p_M(\psi)}{2},
\end{equation}
where $p_M(\psi)$ is the sum of eigenvalues in~\eqref{eq:pure-schmidt-mass}.
A finite protocol attains this value.
\end{theorem}
\begin{proof}
If $M\ge r$, teleportation suffices. For $M<r$, Alice groups the
Schmidt vectors on $B$ into consecutive blocks of size $M$, with a
possibly shorter last block. She will teleport the position $q$ within
a block and send the block label $s$ through a symmetric side channel.
Specifically, she identifies $\ket i_B$ with $\ket q_Q\ket s_S$ for
$i=Ms+q$, $1\le q\le M$, and $0\le s<\lceil r/M\rceil$.
Write $\ket\psi_{AQS}$ for the resulting vector.

Alice introduces a second copy $S'$ of $S$. The two vectors used in
the protocol are defined as
\begin{align}
 \ket u_{AQSS'}&\coloneqq\ket\psi_{AQS}\ket0_{S'},\label{eq:pure-u}\\
 \ket\Omega_{AQSS'}&\coloneqq
 \frac{\ket u+\swap_{SS'}\ket u}{\sqrt{2(1+p_M(\psi))}} .
 \label{eq:pure-opt-symmetric}
\end{align}
For each fixed $i$, the two terms in the numerator of
\eqref{eq:pure-opt-symmetric} have labels $(s,0)$ and $(0,s)$ on $SS'$.
They coincide exactly when $s=0$, i.e., when $1\le i\le M$.
Distinct values of $i$ are orthogonal on $A$. Thus
$\bra u\swap_{SS'}\ket u=p_M(\psi)$, verifying the normalization.

Since $\ket\Omega$ is symmetric on $SS'$, Alice prepares it locally,
applies $W_{d_S}^\dagger$ from~\eqref{eq:ss-channel} on this subspace,
and sends the resulting system through the symmetric side channel.
Bob receives $S$, and the environment receives $S'$. Alice teleports
$Q$ to Bob, who recovers $B$ by reversing the identification above.
Indeed, even in the exchanged term, every pair $(q,0)$ labels a valid
Schmidt vector because the first block is full.

Before Bob's last step, the projector testing for the target is
$P\coloneqq\psi_{AQS}\otimes I_{S'}$. Projecting the exchanged term
onto $\ket\psi_{AQS}$ again selects $s=0$, because the label on $A$
fixes the required block on $S$. It leaves
$\sum_{i=1}^M\lambda_i\ket0_{S'}=p_M(\psi)\ket0_{S'}$. Thus
\begin{align}
 P\ket u&=\ket u,\qquad
 P\swap_{SS'}\ket u=p_M(\psi)\ket u,\label{eq:pure-construction-projection}\\
 \norm{P\ket\Omega}^2
 &=\frac{(1+p_M(\psi))^2}{2(1+p_M(\psi))}
 =\frac{1+p_M(\psi)}2 .
\end{align}

For the converse, Bob can wait for all messages before decoding.
He then holds his $M$-dimensional share of $\Phi_M$ and one share
of a state supported on a symmetric subspace. In
Appendix~\ref{app:pure}, we show that the identity term in the
symmetric projector contributes at most $1/2$ to the squared fidelity.
The swap term contributes at most $p_M(\psi)/2$ by the same splitting
of the eigenvalues as in~\eqref{eq:schmidt-cutoff}.
\end{proof}

\subsection{Four equivalent error criteria}
Suppose now that the target is a maximally entangled state.
How does the squared fidelity in \cref{thm:pure-fidelity} determine
the trace distance, which we use to define entanglement cost?
The key is that Alice and Bob can randomize the output without
changing its overlap with the target. We give a finite randomization
that also relates entanglement distillation to quantum communication.
For approximate teleportation by one-way local operations and classical
communication, Holdsworth, Singh, and Wilde established the equality
of the two channel errors below~\cite[Proposition~1]{HSW23}.

Let $\rho$ be a shared bipartite state. Write $\sigma$ for a state
Alice and Bob can generate with $\rho$ and forward symmetric assistance,
and $\widehat{\mathcal I}$ for a channel they can implement with these
resources. For a positive integer $K$, the targets are the maximally
entangled state $\Phi_K$ in~\eqref{eq:maximally-entangled-state}
and the identity channel $\id_K$ on a $K$-dimensional system,
respectively. For a pure input
$\varphi_{RA}$ with $d_R=d_A=K$, let
$\widehat\varphi_{RB}\coloneqq(\id_R\otimes\widehat{\mathcal I})(\varphi_{RA})$,
identifying $B$ with $A$. Using the criteria in~\eqref{eq:errors},
\eqref{eq:comm-error}, and~\eqref{eq:diamond-error}, the four
optimal errors are defined as
\begin{align}
 e_F(\rho,K)&\coloneqq\inf_\sigma(1-F(\sigma,\Phi_K)),\label{eq:error-phi-f}\\
 e_T(\rho,K)&\coloneqq\inf_\sigma\tfrac12\norm{\sigma-\Phi_K}_1,\label{eq:error-phi-t}\\
 e_{\mathrm{com}}(\rho,K)&\coloneqq
 \inf_{\widehat{\mathcal I}}\max_{\varphi_{RA}}(1-F(\widehat\varphi,\varphi)),\label{eq:error-id-f}\\
 e_\diamond(\rho,K)&\coloneqq
 \inf_{\widehat{\mathcal I}}\tfrac12\norm{\widehat{\mathcal I}-\id_K}_\diamond .
 \label{eq:error-id-t}
\end{align}

\begin{theorem}[Entanglement distillation and quantum communication]\label{thm:four-errors}
Let $\rho$ be any bipartite state and $K$ a positive integer.
Suppose that Alice and Bob share $\rho$ and can use local operations
and forward symmetric side channels~\eqref{eq:ss-channel}.
For generating $\Phi_K$ in~\eqref{eq:maximally-entangled-state}, consider
the optimal infidelity $e_F$ and normalized trace distance $e_T$
in~\eqref{eq:error-phi-f} and~\eqref{eq:error-phi-t}. For simulating
the $K$-dimensional identity channel, consider the optimal worst-case
infidelity $e_{\mathrm{com}}$ and normalized diamond distance $e_\diamond$
in~\eqref{eq:error-id-f} and~\eqref{eq:error-id-t}. Then
\begin{equation}\label{eq:four-errors}
 e_F(\rho,K)=e_T(\rho,K)
 =e_{\mathrm{com}}(\rho,K)=e_\diamond(\rho,K).
\end{equation}
A finite protocol achieving any one of these tasks with error at
most $\eps\in[0,1]$ gives a finite protocol for each of the others
with error at most $\eps$.
\end{theorem}
\begin{proof}
We first show that $e_T\le e_F$. Let $\sigma$ be any output state,
and set $f\coloneqq\bra{\Phi_K}\sigma\ket{\Phi_K}$. Alice and Bob
want $\ket{\Phi_K}$ to be an eigenvector of their output with
eigenvalue $f$. To accomplish this, Alice selects individual signs for the
basis vectors and selects a cyclic permutation. She communicates her
choices to Bob. They each apply the indicated signs and then the
shift, and they discard the record of their choices.

Here is how to select the signs using few random bits. Write
$m\coloneqq\lceil\logtwo K\rceil$, and let $x_i$ be the $m$-bit
representation of $i-1$ for $1\le i\le K$. Alice independently
samples a uniform $m$-bit string $a$, a fair bit $b$, and a uniform
integer $t$ in $\{0,\ldots,K-1\}$. The signs, shift, and local unitary
are defined as
\begin{align}
 s_i&\coloneqq(-1)^{a\cdot x_i+b},\qquad
 \pi_t(i)\coloneqq 1+((i-1+t)\bmod K),\\
 U&\coloneqq\sum_{i=1}^K s_i\ket{\pi_t(i)}\bra i .
\end{align}
The inner product is modulo two. Each sign is fair because of $b$.
For $i\ne j$, the strings differ in some bit. Flipping the corresponding
bit of $a$ reverses $s_i s_j$, so $\mathbb E[s_i s_j]=0$.
Thus the signs are pairwise independent. Alice can sample $t$
exactly for any $K$ by measuring a uniform superposition of $K$
basis vectors. Her choices have entropy $m+1+\logtwo K$ bits,
and she can communicate $(a,b,t)$ using $2m+1$ bits.

Each $U\otimes U$ fixes $\ket{\Phi_K}$. Averaging first over the signs
and then over the shift gives
\begin{equation}\label{eq:average-signed-shift}
 \mathbb E[U\otimes U]\ket i\ket j
 =\frac{\delta_{ij}}{K}\sum_{k=1}^K\ket k\ket k
 =\Phi_K\ket i\ket j .
\end{equation}
Consequently, the averaged output state $\bar\sigma$ satisfies
\begin{equation}\label{eq:maxent-isotropic}
 \bar\sigma\ket{\Phi_K}
 =\mathbb E[U\otimes U]\sigma\ket{\Phi_K}
 =f\ket{\Phi_K}.
\end{equation}
The restriction of $\bar\sigma$ to the orthogonal complement is
positive with trace $1-f$. Thus
$\norm{\bar\sigma-\Phi_K}_1=(1-f)+(1-f)$, as required.

For $e_\diamond\le e_T$, Alice and Bob use $\sigma$ for teleportation.
For every input, including its reference, the output is a channel
applied to $\sigma$. Replacing $\sigma$ by $\Phi_K$ would produce
the ideal output. Contractivity of trace distance therefore gives
the desired bound, uniformly in the input.

For $e_{\mathrm{com}}\le e_\diamond$, test the output with the projector
$\varphi$ onto the ideal output. The difference in acceptance
probabilities is $1-F(\widehat\varphi,\varphi)$, which is at most
the trace distance. Finally, $e_F\le e_{\mathrm{com}}$ because Alice
can prepare $\Phi_K$ locally and send one share through the simulated
channel. Each step uses a finite protocol and preserves the error
bound, closing the chain of inequalities.
\end{proof}

\subsection{Exact costs and yields}
For a maximally entangled target $\Phi_K$, the nonzero eigenvalues of
either marginal are all $1/K$. We can thus evaluate all four errors
in~\eqref{eq:four-errors} when the initial state is maximally entangled.
The same calculation applies when Bob has to return each output
before Alice receives the next input.

\begin{corollary}[Entanglement conversion]\label{cor:maxent-exact-error}
Let $M,K$ be positive integers and let $\Phi_M$ and $\Phi_K$ be the
maximally entangled states in~\eqref{eq:maximally-entangled-state}.
Starting with $\Phi_M$, the minimum normalized trace distance~\eqref{eq:errors}
from $\Phi_K$ over protocols $\Lambda$ using local operations and
forward symmetric side channels~\eqref{eq:ss-channel} is
\begin{equation}\label{eq:maxent-trace-exact}
 \min_\Lambda\tfrac12\norm{\Lambda(\Phi_M)-\Phi_K}_1
 =\tfrac12\left(1-\min\{1,M/K\}\right).
\end{equation}
This value is also the minimum for the two state errors and the two
identity channel simulation errors
in~\eqref{eq:error-phi-f}--\eqref{eq:error-id-t} with $\rho=\Phi_M$.
For $K=d^n$, with $d,n$ positive integers,
it is the minimum error for simulating $n$ uses of the $d$-dimensional
identity channel under either the parallel criterion~\eqref{eq:diamond-error}
or the sequential criterion~\eqref{eq:adaptive}.
\end{corollary}
\begin{proof}
Substitute $p_M(\Phi_K)=\min\{1,M/K\}$ into~\eqref{eq:pure-fidelity-exact}.
Applying \cref{thm:four-errors} gives~\eqref{eq:maxent-trace-exact}
and establishes the claim for parallel simulation. For sequential simulation, Alice and Bob
prepare the same approximation to $\Phi_K=\Phi_d^{\otimes n}$ before
receiving any inputs. They teleport one input at a time. For each
adaptive test the entire procedure, including the test, is a channel
on the prepared state. Contractivity gives the same error bound.
Conversely, sending one share of each of $n$ maximally entangled
states through the simulator is a permissible test that prepares an
approximation to $\Phi_K$.
\end{proof}

With no initial entanglement, take $M=1$ in~\eqref{eq:maxent-trace-exact}.
The optimal squared fidelity is $(K+1)/(2K)$, in agreement with the
two-extension threshold for isotropic states~\cite[Theorem~III.8]{JV13}
for $K\ge2$. In particular, the minimum trace distance in generating
one ebit is $1/4$.

\begin{corollary}[One-shot costs and yields]\label{cor:exact-cost-yield}
Let $K,M,d,n$ be positive integers, and let $\eps\in[0,1]$.
Let $\id_K$ denote the identity channel on a $K$-dimensional system.
With forward symmetric side channels~\eqref{eq:ss-channel}, the one-shot
costs in~\eqref{eq:cost-state-one}, \eqref{eq:cost-channel-one}, and
\eqref{eq:seq-one} of maximally entangled states~\eqref{eq:maximally-entangled-state}
and identity channels satisfy
\begin{align}
 \Cost{\eps}(\Phi_K)=\Cost{\eps}(\id_K)
 &=\logtwo\max\{1,\lceil K(1-2\eps)\rceil\},\label{eq:exact-cost}\\
 \Seq{n}{\eps}(\id_d)&=\Cost{\eps}(\Phi_{d^n}).\label{eq:sequential-exact}
\end{align}
The one-shot distillable entanglement~\eqref{eq:yield-one} and quantum
capacity~\eqref{eq:cap-one} satisfy
\begin{equation}\label{eq:exact-yield}
 \Yield{\eps}(\Phi_M)=\Qyield{\eps}(\id_M)
 =\begin{cases}
 \logtwo\lfloor M/(1-2\eps)\rfloor & \eps<1/2,\\
 +\infty & \eps\ge1/2 .
 \end{cases}
\end{equation}
\end{corollary}
\begin{proof}
By~\eqref{eq:maxent-trace-exact}, error at most $\eps$ is equivalent
to $M\ge K(1-2\eps)$. Minimizing over positive integers $M$ gives
\eqref{eq:exact-cost} and~\eqref{eq:sequential-exact}. Fixing $M$
instead, the largest admissible integer $K$ is
$\lfloor M/(1-2\eps)\rfloor$ for $\eps<1/2$. Every $K$ is admissible
for $\eps\ge1/2$. Finally, Alice can distribute $\Phi_M$ using one
call to $\id_M$ or implement $\id_M$ by teleportation using $\Phi_M$.
Thus either resource gives the same yield by \cref{thm:four-errors}.
\end{proof}

For example, fix $d\ge2$ and $0\le\eps<1/2$. The cost of $n$ uses
of $\id_d$ and the yield from these uses differ from $n\logtwo d$
by at most a constant independent of $n$. More precisely,
\eqref{eq:exact-cost}--\eqref{eq:exact-yield} give
\begin{align}
 \Seq{n}{\eps}(\id_d)
 &=n\logtwo d+\logtwo(1-2\eps)+o(1),\\
 \Qyield{\eps}(\id_d^{\otimes n})
 &=n\logtwo d-\logtwo(1-2\eps)+o(1).
\end{align}
Indeed, replacing a positive number $x$ by its floor or ceiling
changes its logarithm by a quantity tending to zero as $x\to\infty$.
\subsection{The trace distance for an arbitrary pure target}\label{sec:trace}
For a general pure state, the random signs and shifts used in
\cref{thm:four-errors} can change the target. How should Alice modify
the preparation in~\eqref{eq:pure-opt-symmetric} to minimize the trace
distance? She can change the Schmidt coefficients of the vector used
in that construction and randomize which $M$ labels occupy the first
block. The probability $t_i$ that label $i$ belongs to this block is
the only information about the random choice that we need.

For the Schmidt coefficients in~\eqref{eq:schmidt} and $1\le M\le r$,
the optimal error and a function of $z\ge0$ are defined as
\begin{align}
 e_M^{\ssr}(\psi)&\coloneqq\inf_\Lambda\tfrac12\norm{\Lambda(\Phi_M)-\psi}_1,
 \label{eq:pure-opt-trace}\\
 m_M(z)&\coloneqq\min_{\substack{0\le t_i\le1\\\sum_i t_i=M}}
 \sum_{i=1}^r\frac{2\lambda_i}{1+2z+t_i}.\label{eq:trace-root}
\end{align}
Here $\Lambda$ ranges over the protocols of~\eqref{eq:cost-state-one}.
For $M>r$, we set $e_M^{\ssr}(\psi)=0$, as teleportation suffices.

\begin{theorem}[Exact trace distance]\label{thm:exact-trace}
For a pure state $\psi_{AB}$ in~\eqref{eq:schmidt} of Schmidt rank
$r$ and an integer $1\le M\le r$, the minimum normalized trace
distance~\eqref{eq:pure-opt-trace} attainable from $\Phi_M$
in~\eqref{eq:maximally-entangled-state} with free forward symmetric
side channels~\eqref{eq:ss-channel} is the unique $z\in[0,1/2)$
satisfying $m_M(z)=1$ in~\eqref{eq:trace-root}. A finite protocol
attains this minimum. For $p=p_M(\psi)$ in~\eqref{eq:pure-schmidt-mass},
\begin{equation}\label{eq:pure-simple}
 \frac{1-p}{2}\le e_M^{\ssr}(\psi)\le\frac{\sqrt{9-8p}-1}{4}.
\end{equation}
\end{theorem}

In Appendix~\ref{app:trace} we construct a projection test and a
preparation protocol with matching errors. To evaluate~\eqref{eq:trace-root},
choose $b>0$ so that $\sum_i t_i=M$, where the entries are defined as
\begin{equation}\label{eq:trace-clipping}
 t_i\coloneqq\min\{1,\max\{0,b\sqrt{\lambda_i}-1-2z\}\}.
\end{equation}
The sum is continuous and nondecreasing in $b$, ranging from zero
to $r$. Any $b$ giving the required sum works.
Each entry minimizes $2\lambda_i/(1+2z+t_i)+2t_i/b^2$ on $[0,1]$,
by differentiation. The added terms sum to the constant $2M/b^2$.
Thus two scalar searches suffice, one for $b$ and one for $z$.

For example, let $M=1$ and $\lambda=(3/5,2/5)$. Substituting
$b=2(\sqrt{3/5}+\sqrt{2/5})$ and
$z=\sqrt6/5-1/4$ in~\eqref{eq:trace-clipping} gives
$t=(7/10,3/10)$ and $m_1(z)=1$. Here~\eqref{eq:opt-trace-test} gives
$x_1=x_2=1/\sqrt2$. Alice uses $\ket{\Phi_2}$ in place of the
target vector in~\eqref{eq:pure-opt-symmetric} and places the more
likely label first with probability $7/10$. The optimal trace distance is
about $0.240$, whereas the minimum infidelity is $0.200$
by~\eqref{eq:pure-fidelity-exact}.

If the tolerance $\eps\in[0,1/2)$ is fixed, a single scalar search
gives the cost. Set $z=\eps$ in~\eqref{eq:trace-clipping} and choose
$b>0$ so that
\begin{equation}\label{eq:inverse-sum}
 \sum_{i=1}^r\frac{2\lambda_i}{1+2\eps+t_i}=1 .
\end{equation}
Such a choice exists because the left-hand side varies continuously
from $2/(1+2\eps)>1$ to $1/(1+\eps)\le1$.
Then the one-shot cost in~\eqref{eq:cost-state-one} is
\begin{equation}\label{eq:inverse-cost}
 \Cost{\eps}(\psi)=\logtwo\left\lceil\sum_i t_i\right\rceil.
\end{equation}
Indeed, let $u_i\in[0,1]$ satisfy
$\sum_i 2\lambda_i/(1+2\eps+u_i)\le1$.
The minimizing property of each entry in~\eqref{eq:trace-clipping}
and the equality in~\eqref{eq:inverse-sum} give
\begin{equation}
 1+\frac{2}{b^2}\sum_i t_i
 \le\sum_i\frac{2\lambda_i}{1+2\eps+u_i}+\frac{2}{b^2}\sum_i u_i
 \le 1+\frac{2}{b^2}\sum_i u_i.
\end{equation}
Thus $\sum_i u_i\ge\sum_i t_i$. Conversely, we can increase the
$t_i$ up to one until their sum reaches its ceiling. This can only
decrease the sum in~\eqref{eq:inverse-sum}. \Cref{thm:exact-trace} gives~\eqref{eq:inverse-cost}.
In particular, zero error requires $t_i=1$ for every $i$, so preparing
$n$ copies exactly costs $n\logtwo r$ ebits.

\subsection{How much entanglement suffices for many copies?}
How many additional ebits are needed to meet a fixed error tolerance
when preparing many copies of a pure state? The calculation
reduces to counting the most probable strings of Schmidt labels, as
in fixed-length source coding~\cite{DL15,Hayashi02}.
For the distribution $\lambda$ in~\eqref{eq:schmidt}, let $I$ be a
random label with $\Pr\{I=i\}=\lambda_i$. Its entropy and entropy
variance are defined as
\begin{equation}\label{eq:pure-variance}
 H\coloneqq\mathbb E[-\logtwo\lambda_I],\qquad
 V\coloneqq\mathbb E[(-\logtwo\lambda_I-H)^2].
\end{equation}

\begin{theorem}[Pure-state asymptotics]\label{thm:pure-asymptotics}
Let $\psi_{AB}$ be a pure state with Schmidt coefficients $\lambda$
in~\eqref{eq:schmidt} and $H,V$ in~\eqref{eq:pure-variance}.
With free forward symmetric side channels~\eqref{eq:ss-channel},
for fixed $0<\eps<1/2$ and $V>0$, the one-shot cost
in~\eqref{eq:cost-state-one} satisfies
\begin{equation}\label{eq:pure-trace-second-order}
 \Cost{\eps}(\psi^{\otimes n})
 =nH+\sqrt{nV}\,\Phi^{-1}(1-\eps-2\eps^2)-\tfrac12\logtwo n+O(1),
\end{equation}
where $\Phi$ is the standard normal distribution function. The bounded
remainder depends only on $\lambda$ and $\eps$. For $V=0$ and $\eps\in[0,1]$, the exact
cost is $\logtwo\max\{1,\lceil(1-2\eps)r^n\rceil\}$, where $r$ is the Schmidt rank.

For $0\le R<H$ and $M_n\coloneqq\lfloor2^{nR}\rfloor$, the optimal
error in~\eqref{eq:pure-opt-trace} satisfies
\begin{equation}\label{eq:pure-exponent}
 \lim_{n\to\infty}-\frac1n\logtwo\!\left(\tfrac12-e_{M_n}^{\ssr}(\psi^{\otimes n})\right)
 =\min_q\left[D(q\Vert\lambda)+\max\{H(q)-R,0\}\right].
\end{equation}
The minimum is over distributions on the $r$ Schmidt labels,
$H(q)$ is Shannon entropy, and
$D(q\Vert\lambda)\coloneqq\sum_{i:q_i>0}q_i\logtwo(q_i/\lambda_i)$.
\end{theorem}

Why does the normal quantile involve $1-\eps-2\eps^2$?
Setting the upper bound in~\eqref{eq:pure-simple} equal to $\eps$
gives this value of $p$. For $V>0$, randomizing the first block
changes the required mass by at most $O(1/\sqrt n)$. We prove this
estimate and \cref{thm:pure-asymptotics} in Appendix~\ref{app:trace}.
By contrast, for infidelity the required mass is exactly $1-2\eps$
by~\eqref{eq:pure-fidelity-exact}.
\section{A one-shot second law of entanglement dynamics}\label{sec:half-error}
Suppose that Alice and Bob spend $\logtwo M$ ebits to prepare a state.
They then try to recover $\logtwo K$ ebits by distillation. If each
step is exact, \cref{cor:maxent-exact-error} implies that $K\le M$.
If both steps are approximate, how much larger than $M$ can $K$ be?
We answer this question for states and channels. The same argument
explains why the optimal simulation error approaches one half below
the assisted quantum capacity.

\subsection{The largest possible difference between yield and cost}
For local operations and classical communication, a one-shot second
law bounds the distillable entanglement in terms of the entanglement
cost and the two errors~\cite[Theorem~2]{Wilde21}. For our assistance,
we can determine the smallest correction that works in all dimensions.
The key is to test the output of the composed protocol directly.

\begin{theorem}[One-shot second law]\label{thm:half-finite-converse}
Let $\eps_1,\eps_2\in[0,1]$ be the error tolerances for formation and
recovery, respectively, and let $t\coloneqq\eps_1+\eps_2$. With free forward
symmetric side channels~\eqref{eq:ss-channel}, the state cost and yield
in~\eqref{eq:cost-state-one} and~\eqref{eq:yield-one}, the channel costs
in~\eqref{eq:cost-channel-one} and~\eqref{eq:seq-one}, and the quantum
capacity in~\eqref{eq:cap-one} satisfy, for $t<1/2$,
\begin{align}
 \Yield{\eps_2}(\rho)&\le\Cost{\eps_1}(\rho)+\logtwo\frac{1}{1-2t},
 \label{eq:second-law-state}\\
 \Qyield{\eps_2}(\cN^{\otimes n})&\le\Cost{\eps_1}(\cN^{\otimes n})+\logtwo\frac{1}{1-2t}
 \label{eq:second-law-channel}\\
 &\le\Seq{n}{\eps_1}(\cN)+\logtwo\frac{1}{1-2t}.
\end{align}
These inequalities hold for every state $\rho_{AB}$, every channel
$\cN\colon A\to B$, and every positive integer $n$. For states and
single channel uses, the supremum of yield minus cost
over all finite dimensions equals $\logtwo(1/(1-2t))$ for $t<1/2$.
For $t\ge1/2$, both suprema are infinite.
\end{theorem}
\begin{proof}
First consider any preparation protocol with initial state $\Phi_M$
and error at most $\eps_1$. Apply a distillation protocol that would
produce $\Phi_K$ with infidelity at most $\eps_2$ on the ideal state.
The probability of passing the projection test onto $\Phi_K$ changes
by at most $\eps_1$, by contractivity of normalized trace distance.
The composed protocol thus converts $\Phi_M$ to a state passing this
test with probability at least $1-\eps_1-\eps_2$. By
\cref{cor:maxent-exact-error},
\begin{equation}\label{eq:two-errors}
 1-\eps_1-\eps_2\le\frac{1+\min\{1,M/K\}}{2}.
\end{equation}
For channels, transmit one share of $\Phi_K$ using any code
in~\eqref{eq:cap-one} for $\cN^{\otimes n}$ with error at most $\eps_2$.
Replace the noisy channel calls by the parallel simulator. Include
the untouched share and the code's side channel output in the reference
in~\eqref{eq:diamond-error}. The acceptance probability after decoding
again changes by at most $\eps_1$, so~\eqref{eq:two-errors} holds.
For $t<1/2$ we have $K\le M/(1-2t)$. Taking logarithms and optimizing
the two protocols gives~\eqref{eq:second-law-state} and
\eqref{eq:second-law-channel}. The sequential bound follows
from~\eqref{eq:sequential-ge}.

To prove sharpness, fix $K$ and set
$M\coloneqq\max\{1,\lceil K(1-2t)\rceil\}$. By~\eqref{eq:maxent-trace-exact},
Alice and Bob can prepare a state $\omega$ from $\Phi_M$ with
$\tfrac12\norm{\omega-\Phi_K}_1\le t$. For $t>0$, choose the target
on the line segment from $\omega$ to $\Phi_K$ by setting
\begin{equation}\label{eq:interpolation}
 \rho_{AB}\coloneqq\frac{\eps_2}{t}\omega+\frac{\eps_1}{t}\Phi_K .
\end{equation}
For $t=0$, choose $\omega=\rho_{AB}=\Phi_K$. In either case,
\begin{equation}\label{eq:interpolated-errors}
 \tfrac12\norm{\rho_{AB}-\omega}_1\le\eps_1,\qquad
 \tfrac12\norm{\rho_{AB}-\Phi_K}_1\le\eps_2 .
\end{equation}
Thus preparing $\omega$ suffices for formation, and doing nothing
suffices for distillation, by the projection test.

For the channel example, take the target to be the channel implemented
by standard teleportation through $\rho_{AB}$. Teleporting through
$\omega$ instead simulates this channel within error $\eps_1$.
Indeed, for any fixed input with reference, teleportation is a channel
on the shared state. The second inequality in~\eqref{eq:interpolated-errors}
likewise shows that the target channel differs from the identity by
at most $\eps_2$ in normalized diamond distance. Testing the pure ideal
output gives communication error at most $\eps_2$ in~\eqref{eq:comm-error}.
For both examples, the yield minus the cost is at least $\logtwo(K/M)$.
As $K\to\infty$, $M/K\to1-2t$ if $t<1/2$, whereas $M=1$ for all $K$
if $t\ge1/2$. This gives the claimed suprema.
\end{proof}

\subsection{Why does the error approach one half?}
Alice can prepare a target state locally or apply a target channel
locally and then teleport Bob's share. Even without entanglement,
\cref{cor:maxent-exact-error} bounds the resulting error by one half
for the entire block. To find when this is optimal, we reverse the
task and distill entanglement.

For a state $\rho_{AB}$, a channel $\cN\colon A\to B$, and integers $n,M\geq1$, the optimal errors with initial state $\Phi_M$
and forward symmetric assistance are defined as
\begin{align}
 \eps_{n,M}(\rho)&\coloneqq\inf_{\Lambda}\tfrac12
 \norm{\Lambda(\Phi_M)-\rho_{AB}^{\otimes n}}_1,\label{eq:half-state-opt-error}\\
 \eps_{n,M}^{\mathrm{par}}(\cN)&\coloneqq\inf_{\widehat\cN_n}\eps_n^{\mathrm{par}},
 \label{eq:half-channel-opt-error}\\
 \eps_{n,M}^{\mathrm{seq}}(\cN)&\coloneqq\inf_{\mathcal S}\eps_n^{\mathrm{seq}},
 \label{eq:half-seq-opt-error}
\end{align}
where the infima range over formation protocols and the simulators
in~\eqref{eq:diamond-error} and~\eqref{eq:adaptive}, respectively.
For either task, take $K=d_B^n$ in~\eqref{eq:maxent-trace-exact}.
Alice teleports the $n$ output systems using the resulting approximation
to $\Phi_{d_B}^{\otimes n}$. The whole block is covered by a single
trace-distance bound. By contractivity, for every $n$ and $M$,
\begin{equation}\label{eq:universal-half-state}
 \max\{\eps_{n,M}(\rho),\eps_{n,M}^{\mathrm{par}}(\cN),
 \eps_{n,M}^{\mathrm{seq}}(\cN)\}
 \leq\tfrac12\left(1-\min\{1,M/d_B^n\}\right).
\end{equation}

Setting $M=1$ rules out a conventional strong converse requiring
the error to converge to one. Morgan and Winter~\cite[Section~IX]{MW14}
observed a related obstruction for assisted quantum communication
using a single large half-erasure channel. We next show when one half
is the best limiting error for preparation and simulation.

Conversely, suppose that $n$ ideal copies of the state or $n$ parallel
channel uses yield $\Phi_K$ with infidelity at most $\eps_2$. Solving
\eqref{eq:two-errors} for $\eps_1$ and taking the infimum over protocols
with initial rank $M$ gives
\begin{equation}\label{eq:half-distillation-bound}
 \eps_{n,M}(\rho)\ge\tfrac12(1-\min\{1,M/K\})-\eps_2
\end{equation}
in the state case. In the channel case, the same lower bound holds for
both simulation errors in~\eqref{eq:half-channel-opt-error} and
\eqref{eq:half-seq-opt-error}. This argument applies even if the
optimal error is an infimum that no protocol attains.

\begin{corollary}[Optimal error below the distillation rate]\label{cor:half-sharp}
For a finite-dimensional state $\rho_{AB}$ and channel $\cN\colon A\to B$,
with free forward symmetric side channels~\eqref{eq:ss-channel}, let
$\Dss(\rho)$ and $\Qss(\cN)$ be the assisted rates in~\eqref{eq:distill-rates}.
For initial states $\Phi_{M_n}$ in~\eqref{eq:maximally-entangled-state} with
$\limsup_n n^{-1}\logtwo M_n<\Dss(\rho)$, the formation error
in~\eqref{eq:half-state-opt-error} satisfies
\begin{equation}\label{eq:half-state-limit}
 \lim_{n\to\infty}\eps_{n,M_n}(\rho)=\tfrac12.
\end{equation}
If $\limsup_n n^{-1}\logtwo M_n<\Qss(\cN)$, the simulation errors
in~\eqref{eq:half-channel-opt-error} and~\eqref{eq:half-seq-opt-error} satisfy
\begin{equation}\label{eq:half-channel-limit}
 \lim_{n\to\infty}\eps_{n,M_n}^{\mathrm{par}}(\cN)
 =\lim_{n\to\infty}\eps_{n,M_n}^{\mathrm{seq}}(\cN)=\tfrac12.
\end{equation}
Consequently, the costs in~\eqref{eq:cost-state} and~\eqref{eq:cost-channel} satisfy
\begin{equation}\label{eq:reverse-cost-bounds}
 \Dss(\rho)\leq\Ec(\rho),\qquad
 \Qss(\cN)\leq\Ep(\cN)\leq\Es(\cN).
\end{equation}
\end{corollary}
\begin{proof}
Under either strict rate hypothesis, by~\eqref{eq:distill-rates} there are codes with error $\eps_{2,n}\to0$
and $\liminf_n n^{-1}\logtwo K_n>\limsup_n n^{-1}\logtwo M_n$.
Thus $M_n/K_n\to0$. The bounds~\eqref{eq:half-distillation-bound}
and~\eqref{eq:universal-half-state} give both limits.
If a cost were strictly below the corresponding distillation rate,
the vanishing-error interpretation of~\eqref{eq:cost-state} and
\eqref{eq:cost-channel} would give protocols with vanishing error
at an intermediate rate. This contradicts the limit just established. The last inequality in~\eqref{eq:reverse-cost-bounds} follows from~\eqref{eq:sequential-ge}.
\end{proof}
\section{Formation of degradable states}\label{sec:states}

Suppose that Alice prepares a purification $\psi_{ABE}$ of the state
$\rho_{AB}$ that she and Bob would like to share. She could teleport
$B$ to Bob and discard $E$. Can she reduce the entanglement cost by
sending part of her state through a symmetric side channel? For a
degradable state, we show how to give Bob side information that
reduces the cost per copy from $H(B)_\rho$, achievable by compression
and teleportation, to $H(B)_\rho-H(AB)_\rho$.

\subsection{Preparing the side information for state merging}

What should Alice send through the symmetric side channel? It helps
to consider what she can afford to lose. The environment of this
channel receives a system $S'$ with the same marginal state as the
system $S$ that Bob receives. If Alice can arrange for $S'$ to play
the role of $E$ in the purification, then Bob can recover $B$ once he
holds the rest of the purification apart from $A$.

Let $V\colon B\to CE'$ be an isometric extension of the degrading
channel in~\eqref{eq:state-deg}, with $E'\simeq E$. The pure state
after Alice applies $V$ is defined as
\begin{equation}\label{eq:degrading-pure}
 \ket{\varphi}_{ACE'E}\coloneqq (I_{AE}\otimes V)\ket{\psi}_{ABE}.
\end{equation}
By degradability, $\varphi_{AE'}=\varphi_{AE}=\psi_{AE}$. However,
equality of these marginals does not imply that exchanging $E'$ and
$E$ leaves the vector in~\eqref{eq:degrading-pure} unchanged. We need
this latter property to use the channel in~\eqref{eq:ss-channel}.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{omega-circuit.pdf}
\caption{Alice prepares the symmetric state in~\eqref{eq:omega}
locally. She applies the isometric extension $V\colon B\to CE'$ of the
degrading channel to a purification $\ket\psi_{ABE}$ of $\rho_{AB}$.
She prepares the qubits $G$ and $H$ in $\ket{+}\coloneqq
(\ket0+\ket1)/\sqrt{2}$ and $\ket1$, respectively. A controlled-NOT
gate from $G$ to $H$ gives $(\ket{01}+\ket{10})_{GH}/\sqrt{2}$.
The controlled swap (two crosses) exchanges $E'$ and $E$ only in
the $\ket1_G$ term. The wire crossing on the right merely groups
$S=E'G$ and $S'=EH$. Alice still holds all six systems.
We adapt the symmetric dilation of Morgan and Winter~\cite[proof of
Lemma~17]{MW14}, using the symmetrization of Smith, Smolin, and
Winter~\cite[proof of Lemma~1]{SSW08}.}\label{fig:omega-circuit}
\end{figure}

We adapt the symmetric dilation of Morgan and Winter~\cite[proof of
Lemma~17]{MW14} to this setting. Alice applies the isometry $J$
in~\eqref{eq:squashed-symmetric-vector} to $E'E$. Since $E'\simeq E$,
a qubit suffices to distinguish the two summands in each direct sum.
With $S\coloneqq E'G$ and $S'\coloneqq EH$, where $G$ and $H$ are
qubits, the resulting state vector is defined as
\begin{equation}\label{eq:omega}
 \ket{\Omega}_{ACSS'}\coloneqq
 \frac{\ket{\varphi}_{ACE'E}\ket{0}_G\ket{1}_H+
 \swap_{E'E}\ket{\varphi}_{ACE'E}\ket{1}_G\ket{0}_H}{\sqrt{2}}.
\end{equation}
Figure~\ref{fig:omega-circuit} depicts a circuit for this preparation.
Exchanging $S$ and $S'$ interchanges the two terms in~\eqref{eq:omega}.
Thus $SS'$ has support in the symmetric subspace. For
$d\coloneqq d_S=2d_E$, Alice applies the inverse $W_d^\dagger$ of the
isometry in~\eqref{eq:ss-channel} on this subspace, obtaining $T_d$.
She keeps $AC$ and sends $T_d$ through $\cS_d$. The isometry $W_d$
of this channel restores the state in~\eqref{eq:omega}, with $S$ now
at Bob and $S'$ in the environment. Figure~\ref{fig:formation} shows
how Alice and Bob complete the protocol.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{formation.pdf}
\caption{Alice and Bob prepare $n$ copies of a degradable state $\rho_{AB}$. Each wire represents one system per copy. The first step prepares $\Omega_{ACSS'}$ in~\eqref{eq:omega}, with $AC$ at Alice, $S$ at Bob, and $S'$ in the environment of the symmetric side channel. Alice transfers $C$ to Bob by state merging, using forward classical communication and $nH(C|S)_\Omega+o(n)$ initial ebits. The systems $A$ and $S'$ serve as the reference. Bob now holds both middle wires and applies the decoder $\cR$ in~\eqref{eq:state-decoder} to $CS$ to recover $B$.}\label{fig:formation}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}[Recovery and the cost of state merging]\label{lem:state-symmetric}
Let $\rho_{AB}$ be a finite-dimensional degradable state as in~\eqref{eq:state-deg}. For every purification $\psi_{ABE}$ and isometric extension $V\colon B\to CE^\prime$ of a degrading channel for this purification, the state $\Omega_{ACSS'}$ in~\eqref{eq:degrading-pure}--\eqref{eq:omega} satisfies
\begin{align}
 \Omega_{AS'}&=\psi_{AE}\otimes\tau_H,\label{eq:omega-complement}\\
 H(C|S)_\Omega&=\Ic{A}{B}_\rho.\label{eq:merge-entropy}
\end{align}
Here $E'\simeq E$, $S=E'G$, and $S'=EH$, with qubits $G,H$. The entropies are defined in~\eqref{eq:cond-entropy}--\eqref{eq:coherent-info}. The maximally mixed qubit state is defined as $\tau_H\coloneqq I_H/2$. There exists a channel $\cR\colon CS\to B$ such that
\begin{equation}\label{eq:state-decoder}
 (\id_A\otimes\cR)(\Omega_{ACS})=\rho_{AB}.
\end{equation}
\end{lemma}
\begin{proof}
Tracing out $G$ eliminates the cross terms in~\eqref{eq:omega}. Upon tracing out $CE'$ as well, we obtain
\begin{equation}
 \Omega_{AEH}=\tfrac12\varphi_{AE}\otimes\proj{1}_H+
              \tfrac12\varphi_{AE'}\otimes\proj{0}_H,
\end{equation}
where we identify $E'$ with $E$ in the second term. Both states on $AE$ are $\psi_{AE}$ by degradability, proving~\eqref{eq:omega-complement}. We then find that
\begin{align}
 H(C|S)_\Omega
 &=H(CS)_\Omega-H(S)_\Omega\\
 &=H(AS')_\Omega-H(S')_\Omega\\
 &=H(AE)_\psi+1-H(E)_\psi-1\\
 &=H(B)_\rho-H(AB)_\rho.
\end{align}
The second equality follows from purity of $\Omega$ and symmetry of
$SS'$. The third follows from~\eqref{eq:omega-complement}. The last
equality follows from purity of $\psi_{ABE}$, proving~\eqref{eq:merge-entropy}.

To see how Bob recovers $B$, let $H_0$ be a qubit purifying $\tau_H$ in a maximally entangled state $\Phi_{H_0H}$. Both $\Omega_{ACSEH}$ and $\psi_{ABE}\otimes\Phi_{H_0H}$ purify the state in~\eqref{eq:omega-complement}. By uniqueness of purification~\cite[Theorem~5.1.1]{WildeBook}, Bob can apply an isometry from the support of $\Omega_{CS}$ to $BH_0$ and discard $H_0$. Preparing a fixed state on the orthogonal complement extends this operation to the channel in~\eqref{eq:state-decoder}.
\end{proof}

\subsection{Entanglement cost and reversibility}

Smith, Smolin, and Winter~\cite[Section~VI]{SSW08} observed that
symmetric assistance leaves the one-way distillable entanglement of
a degradable state unchanged. Leditzky, Datta, and Smith proved that
this one-way rate equals the coherent information~\cite[Proposition~2.4]{LDS17}.
Our task is to prepare the state with that initial entanglement rate.

The remaining task is to transfer $C$ to Bob. Why does it help that
he already holds $S$? Quantum state merging~\cite{HOW07} allows Alice
to transfer $C$ while preserving its correlations with $S$ and a
purifying reference. For $n$ independent copies and $H(C|S)\geq 0$,
the initial entanglement required per copy approaches $H(C|S)$.
In our application, the reference consists of $S'$ and Alice's
system $A$, which she leaves untouched throughout the transfer.

\begin{theorem}[Formation of degradable states]\label{thm:state-cost}
For every finite-dimensional state $\rho_{AB}$ degradable in the sense of~\eqref{eq:state-deg}, the formation cost in~\eqref{eq:cost-state} and the distillable entanglement in~\eqref{eq:distill-rates}, with free forward symmetric side channels~\eqref{eq:ss-channel}, equal the coherent information in~\eqref{eq:coherent-info}. That is,
\begin{equation}\label{eq:state-cost}
 \Ec(\rho_{AB})=\Dss(\rho_{AB})=\Ic{A}{B}_\rho.
\end{equation}
\end{theorem}
\begin{proof}
For a purification $\psi_{ABE}$, quantum data processing~\cite[Theorem~11.9.3]{WildeBook} under the degrading channel and purity give
\begin{equation}\label{eq:nonnegative-deg}
 \Ic{A}{B}_\rho\ge\Ic{A}{E}_\psi=-\Ic{A}{B}_\rho.
\end{equation}
Thus the merging rate $H(C|S)_\Omega$ in~\eqref{eq:merge-entropy} is nonnegative. Alice and Bob prepare $n$ copies of~\eqref{eq:omega} using the side channel in~\eqref{eq:ss-channel}. Taking $A^n(S')^n$ as the reference, they merge $C^n$ with Bob's $S^n$ at vanishing error. By~\eqref{eq:merging-product} in Appendix~\ref{app:merging} with $L=1$, they can do so with an initial Schmidt rank $K_n$ satisfying
\begin{equation}\label{eq:formation-rank}
 \logtwo K_n\le n\Ic{A}{B}_\rho+O(\sqrt{n\logtwo n}).
\end{equation}
The implicit constant depends only on the fixed system dimensions. This counts all initial entanglement, even when $\Ic{A}{B}_\rho=0$. Bob's application of $\cR^{\otimes n}$ from~\eqref{eq:state-decoder} preserves the error bound by contractivity of trace distance.

For the reverse inequality, the hashing inequality~\cite[Theorem~10]{DW05}
gives a one-way distillation protocol at every positive rate below
$\Ic{A}{B}_\rho$. This protocol is allowed in~\eqref{eq:distill-rates}.
The zero rate is always achievable. Together with the composition
bound~\eqref{eq:reverse-cost-bounds} and the preparation just proved, we obtain
\begin{equation}
 \Ic{A}{B}_\rho\le\Dss(\rho)\le\Ec(\rho)\le\Ic{A}{B}_\rho.
\end{equation}
This concludes the proof.
\end{proof}

A pure state has a trivial purifying system. Equation~\eqref{eq:state-cost}
thus recovers the entropy of entanglement $H(A)_\psi$ as the cost of
$\psi_{AB}$ even with symmetric assistance. For a mixed degradable
state, the same equation shows that Alice and Bob can recover
asymptotically as many ebits by distillation as they spend on formation.

\section{Parallel simulation of degradable channels}\label{sec:channels}

In state formation, Alice knows the state she would like to prepare. In channel simulation, an external party supplies the input and can keep a purifying system. We thus need a single decoder for every input and a single state-merging protocol that works even for inputs entangled across the channel uses.

\subsection{One decoder for all input states}

A decoder chosen separately for each input state could require knowledge of the input. We show that it suffices to choose the decoder once for a maximally entangled input state. Let $U\colon A\to BE$ dilate a degradable channel $\cN\colon A\to B$ and let $V\colon B\to CE'$ dilate its degrading channel. The output of $V$ consists of
$C$ and $E'\simeq E$. We again apply $J$ from~\eqref{eq:squashed-symmetric-vector},
with $S=E'G$ and $S'=EH$ as in~\eqref{eq:omega}. The encoding isometry
$W\colon A\to CSS'$ and its channel are defined as
\begin{equation}\label{eq:sym-iso}
 W\coloneqq (I_C\otimes J)(V\otimes I_E)U,\qquad
 \cW(\sigma)\coloneqq W\sigma W^\dagger .
\end{equation}
For every input vector, exchanging $S$ and $S'$ leaves the output
of $W$ unchanged.

\Needspace{6\baselineskip}
\begin{lemma}[Channel factorization]\label{lem:channel-factor}
Let $\cN\colon A\to B$ be finite-dimensional and degradable as in~\eqref{eq:channel-deg}, with complementary channel $\cN^c\colon A\to E$. Let $U\colon A\to BE$ induce $\cN$ and $\cN^c$, and let
$V\colon B\to CE'$ dilate a channel $\cD$ satisfying
$\cD\circ\cN=\cN^c$, with $E'\simeq E$.
Let $W$ and $\cW$ be the encoding in~\eqref{eq:sym-iso}, formed
using the isometry $J$ in~\eqref{eq:squashed-symmetric-vector},
with $S=E'G$, $S'=EH$, and qubits $G,H$.
With conditional entropy and coherent information defined in~\eqref{eq:cond-entropy} and~\eqref{eq:input-info}, respectively, there is a fixed channel $\cR\colon CS\to B$ such that, for every input state $\sigma_A$,
\begin{align}
 (\Tr_{CS}\circ\cW)(\sigma)&=\cN^c(\sigma)\otimes I_H/2,\label{eq:channel-complement}\\
 \cR\circ\Tr_{S'}\circ\cW&=\cN,\label{eq:channel-decoder}\\
 H(C|S)_{\cW(\sigma)}&=I_c(\sigma_A,\cN).\label{eq:channel-conditional}
\end{align}
\end{lemma}
\begin{proof}
Let $\psi_{RA}$ purify $\sigma_A$, and let
$\ket{\xi}_{RBE}\coloneqq(I_R\otimes U)\ket{\psi}_{RA}$. Since
$\cD\circ\cN=\cN^c$, we have
\begin{equation}
 (\id_R\otimes\cD)(\xi_{RB})
 =(\id_R\otimes\cN^c)(\psi_{RA})=\xi_{RE}.
\end{equation}
Thus $\xi_{RB}$ is degradable. Apply \cref{lem:state-symmetric}
to $\xi_{RB}$ with $R$ in place of $A$. Tracing out $R$
in~\eqref{eq:omega-complement} gives~\eqref{eq:channel-complement}.
Equation~\eqref{eq:merge-entropy} gives~\eqref{eq:channel-conditional},
since $\Ic{R}{B}_\xi=H(B)_\xi-H(E)_\xi=I_c(\sigma_A,\cN)$.

To choose the decoder, apply~\eqref{eq:state-decoder} once, with
$\psi_{RA}$ maximally entangled and $R\simeq A$. The resulting
channel on the left of~\eqref{eq:channel-decoder} has the same
Choi state~\eqref{eq:choi-definition} as $\cN$. Since the Choi state
determines the channel, this choice works on every input.
\end{proof}

\subsection{Quantum channel merging with partial side information}\label{sec:partial}

How can Alice transfer $C$ in~\eqref{eq:sym-iso} to Bob if neither
party knows the input state? Gour and Wilde introduced quantum
channel merging and determined the optimal net entanglement gain
when the receiver holds the entire environment of the channel to
the sender~\cite[Theorem~10 and Proposition~24]{GW21}. In our
application, the environment of the channel to Alice is $SS'$,
of which Bob holds only $S$. To see why this matters, suppose
that $C$ and $S'$ form a maximally entangled pair and $S$ is trivial.
A receiver with $SS'$ can prepare the desired pair locally. With
access to $S$ alone, Bob has to become entangled with an inaccessible
system.

Consider an arbitrary isometry $W\colon A\to CSS'$ and its associated
channel $\cW(\cdot)\coloneqq W(\cdot)W^\dagger$. A source applies
$\cW^{\otimes n}$ to an arbitrary input on $A^n$, possibly entangled
with a reference. Alice receives $C^n$, Bob receives $S^n$, and
neither party can access $(S')^n$. Their goal is for Bob to hold
$C^nS^n$ while preserving the joint state with $(S')^n$ and the
reference. For this transfer, they can use local operations,
forward classical communication, and the state $\Phi_K$
in~\eqref{eq:maximally-entangled-state}.

Let $\mathcal L$ denote the resulting channel from $C^nS^n$ to
Bob's copies of these systems, with $\Phi_K$ included in its
implementation. Identifying Bob's output systems with the original
ones, we define the error as in~\eqref{eq:diamond-error} by
\begin{equation}\label{eq:partial-error}
 e_n(\mathcal L,W)\coloneqq\tfrac12
 \norm{(\mathcal L\otimes\id_{(S')^n})\circ\cW^{\otimes n}
       -\cW^{\otimes n}}_\diamond .
\end{equation}
We count all initial entanglement. The parties need not return
any ebits at the end. For $\eps\in[0,1]$, the one-shot and asymptotic costs
are defined as
\begin{align}
 E_{\mathrm{merge}}^\eps(W^{\otimes n})
 &\coloneqq\min_{K,\mathcal L}\{\logtwo K:e_n(\mathcal L,W)\le\eps\},
 \label{eq:partial-one}\\
 E_{\mathrm{merge}}(W)
 &\coloneqq\lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \frac1n E_{\mathrm{merge}}^\eps(W^{\otimes n}).
 \label{eq:partial-cost}
\end{align}
The minimum is over positive integers $K$ and protocols as above.
Teleporting $C^n$ is always feasible.

We also determine what happens if the initial entanglement rate is
too low. Following the approach in~\cite{Sharma14,LWD16}, we use
the R\'enyi entropy of order $\gamma\in(0,1)\cup(1,\infty)$, defined as
\begin{equation}\label{eq:partial-renyi}
 H_\gamma(B)_\rho\coloneqq
 \frac{1}{1-\gamma}\logtwo\Tr[\rho_B^\gamma].
\end{equation}
It converges to $H(B)_\rho$ as $\gamma\to1$, by l'H\^opital's rule.

\begin{theorem}[Quantum channel merging with partial side information]\label{thm:partial}
Let $W\colon A\to CSS'$ be an isometry and let
$\cW(\cdot)\coloneqq W(\cdot)W^\dagger$. For the transfer of $C^n$
from Alice to Bob, who holds $S^n$, suppose that $(S')^n$ is
inaccessible. A single protocol must preserve the joint state with
$(S')^n$ and an arbitrary reference for every input to $W^{\otimes n}$,
including inputs entangled across uses. During the transfer the only
resources are local operations, forward classical communication, and
a shared maximally entangled state~\eqref{eq:maximally-entangled-state}.
In particular, the parties have no symmetric side channel for this step.
The initial entanglement cost in~\eqref{eq:partial-error}--\eqref{eq:partial-cost}
satisfies
\begin{equation}\label{eq:partial-rate}
 E_{\mathrm{merge}}(W)=\max\{0,h_W\},\qquad
 h_W\coloneqq\max_{\sigma_A} H(C|S)_{\cW(\sigma_A)} ,
\end{equation}
where the maximum is over input states and the conditional entropy
is defined in~\eqref{eq:cond-entropy}. For all sufficiently large $n$,
there is a protocol using $\Phi_{K_n}$ in~\eqref{eq:maximally-entangled-state}
and one forward message of $O(n)$ bits such that
\begin{equation}\label{eq:partial-achieve}
 \logtwo K_n\le\max\{0,nh_W+c\sqrt{n\logtwo(n+1)}\},
 \qquad e_n(\mathcal L,W)\le 3(n+1)^{-3}.
\end{equation}
The constant $c>0$ and the implicit constant in $O(n)$ depend only on the system dimensions.

Conversely, for every protocol using $\Phi_K$, every input state
$\sigma_A$, and every $\alpha>1$, let $\beta\coloneqq\alpha/(2\alpha-1)$
and $\theta\coloneqq\cW(\sigma_A)$. With the R\'enyi entropies
in~\eqref{eq:partial-renyi}, the error satisfies
\begin{equation}\label{eq:partial-converse}
 1-e_n(\mathcal L,W)\le
 2^{-n\frac{\alpha-1}{\alpha}
 [H_\alpha(CS)_\theta-H_\beta(S)_\theta-(\logtwo K)/n]}.
\end{equation}
\end{theorem}
\begin{proof}
For the converse, the source can supply $n$ copies of a purification
of any input state $\sigma_A$. A successful protocol must therefore
merge $n$ copies of the resulting state on $CS$ and preserve their
purification. This observation leads to~\eqref{eq:partial-converse},
as we show in Appendix~\ref{app:partial-converse}.

Choose $\sigma_A$ attaining the maximum in~\eqref{eq:partial-rate}.
For any rate $r<h_W$, we can take $\alpha>1$ sufficiently close
to one that $H_\alpha(CS)_\theta-H_\beta(S)_\theta>r$.
Thus, if $\logtwo K\le nr$, the error approaches one exponentially
fast. This proves the lower bound in~\eqref{eq:partial-rate} because
the initial cost is always nonnegative.

For achievability, we follow the postselection approach to quantum
channel merging~\cite{CKR09,GW21}. Alice and Bob randomly permute
their shares in the same way before merging. Bob undoes the permutation
afterward. It then suffices to merge a purification of a particular
mixture of product states. Each component has conditional entropy
per copy at most $h_W$. Preserving coherence among the components
costs at most a logarithmic correction to our bound because their
number grows only polynomially in $n$. We prove~\eqref{eq:partial-achieve}
in Appendix~\ref{app:merging}, which establishes the upper bound
in~\eqref{eq:partial-rate}.
\end{proof}

In particular, if $h_W<0$, then no initial entanglement is necessary
for all sufficiently large $n$ to achieve the vanishing error
in~\eqref{eq:partial-achieve}. When $h_W=0$, the bound allows a
sublinear initial supply. The strong converse in~\eqref{eq:partial-converse}
concerns the transfer with $(S')^n$ preserved. Simulating a channel
after discarding $(S')^n$ imposes a weaker requirement.

For example, let $A$ and $S$ be trivial and let $W$ prepare
$\Phi_d$ on $CS'$. For $K=1$, taking $\alpha\to\infty$
in~\eqref{eq:partial-converse} gives $e_n\ge1-d^{-n}$. Alice can
attain this error by measuring $C^n$ in the Schmidt basis and
telling Bob which basis state to prepare. The resulting uniform
mixture of the $d^n$ matching basis pairs has the target as an
eigenvector of eigenvalue $d^{-n}$, giving the claimed distance.
If we discard $(S')^n$, Bob can prepare the maximally mixed marginal
locally with zero error.

\subsection{From state merging to channel simulation}

After Alice uses the symmetric side channel, she holds $C$, Bob holds
$S$, and neither has access to $S'$. We can now apply \cref{thm:partial}
to transfer $C$ to Bob. The following consequence applies to every
isometry with the symmetry of~\eqref{eq:sym-iso}.

\begin{corollary}[Simulation from a symmetric isometry]\label{prop:uniform}
Let $W\colon A\to CSS'$ be a finite-dimensional isometry with $S\simeq S'$ whose image is invariant pointwise under exchange of $S$ and $S'$. Let $\cW(\cdot)\coloneqq W(\cdot)W^\dagger$ and let $\cR\colon CS\to B$ be a channel. Let $h_W$ be the maximum conditional entropy in~\eqref{eq:partial-rate}. The simulated channel is defined as
\begin{equation}\label{eq:sym-rate}
 \cN\coloneqq\cR\circ\Tr_{S'}\circ\cW.
\end{equation}
Then $h_W\ge0$, and the parallel cost with free forward symmetric side channels~\eqref{eq:ss-channel} in~\eqref{eq:cost-channel} satisfies $\Ep(\cN)\le h_W$. For all sufficiently large $n$, an error of at most $3(n+1)^{-3}$
in~\eqref{eq:diamond-error} is achievable with initial state
$\Phi_{K_n}$ in~\eqref{eq:maximally-entangled-state} satisfying
\begin{equation}\label{eq:uniform-rate}
 \logtwo K_n\le nh_W+O(\sqrt{n\logtwo n}),
\end{equation}
where the implicit constant depends only on the system dimensions.
\end{corollary}

\begin{proof}
For a pure input state, purity and symmetry give
$H(C|S)=H(S')-H(S)=0$. Thus the maximum $h_W$ is nonnegative.
To implement the encoding, Alice uses the local isometry
\begin{equation}\label{eq:local-preimage}
 (I_C\otimes W_{d_S}^\dagger)W\colon A\to CT_{d_S},
\end{equation}
where $W_{d_S}$ is the isometry of the symmetric side channel
in~\eqref{eq:ss-channel}. The map in~\eqref{eq:local-preimage}
preserves inner products because $W$ has symmetric range.
Alice retains $C$ and sends $T_{d_S}$ through this channel.
Thus she implements $W$ with $S$ at Bob and $S'$ in the environment.

After $n$ uses, Alice and Bob apply \cref{thm:partial}, taking $S'$
as the inaccessible system. Since $h_W$ is nonnegative,
\eqref{eq:partial-achieve} gives~\eqref{eq:uniform-rate}. Bob applies
$\cR^{\otimes n}$ to the merged systems. Discarding $(S')^n$ and
decoding cannot increase the error in~\eqref{eq:partial-error}.
By~\eqref{eq:sym-rate}, the resulting channel thus simulates
$\cN^{\otimes n}$ with vanishing error in~\eqref{eq:diamond-error}.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Parallel cost of a degradable channel]\label{thm:channel-cost}
Let $\cN\colon A\to B$ be finite-dimensional and degradable as in~\eqref{eq:channel-deg}, with complementary channel $\cN^c$. Its parallel cost and assisted quantum capacity with free forward symmetric side channels~\eqref{eq:ss-channel}, defined in~\eqref{eq:cost-channel} and~\eqref{eq:distill-rates}, satisfy
\begin{equation}\label{eq:channel-cost}
 \Ep(\cN)=\Qss(\cN)=Q(\cN)
 =I_c(\cN),
\end{equation}
where $Q(\cN)$ is the unassisted quantum capacity in~\eqref{eq:unassisted} and $I_c(\cN)$ is the coherent information of the channel in~\eqref{eq:opt-info}.
\end{theorem}
\begin{proof}
Equations~\eqref{eq:channel-decoder}--\eqref{eq:channel-conditional} identify $h_W$ in~\eqref{eq:partial-rate} with $I_c(\cN)$ in~\eqref{eq:opt-info}. Thus \cref{prop:uniform} gives the upper bound.

Conversely, by~\eqref{eq:reverse-cost-bounds} and the inclusion of unassisted codes,
\begin{equation}
 \Ep(\cN)\ge\Qss(\cN)\ge Q(\cN)
 =I_c(\cN).
\end{equation}
The equality is the quantum capacity formula for degradable channels~\cite{DS05,SSW08},
also given in~\cite[Theorem~24.3.1 and Eq.~(24.84)]{WildeBook}.
The worst-case trace distance there and the infidelity in~\eqref{eq:comm-error}
vanish together. For each pure input the infidelity is at most the
normalized trace distance by the projection test, and the distance
is at most the square root of the infidelity by~\eqref{eq:fvdg}.
Together these bounds give~\eqref{eq:channel-cost}, including the capacity
equality of Smith, Smolin, and Winter~\cite[Theorem~6]{SSW08}.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=.88\linewidth]{error.pdf}
\caption{Alice and Bob simulate a degradable channel $\cN$ of positive quantum capacity $Q(\cN)$ in parallel, with free forward symmetric side channels.
The vertical axis gives the limiting optimal half-diamond error for
initial Schmidt rank $\lfloor 2^{nR}\rfloor$ at blocklength $n$.
The blue line gives the error below capacity and the red line gives
the error above capacity. The open circles leave the value at capacity unspecified.}
\label{fig:error}
\end{figure}
\subsection{Entanglement cost at a fixed error}

Could Alice and Bob save entanglement by tolerating a small constant
error? Figure~\ref{fig:error} illustrates the answer for a degradable
channel. Above capacity, \cref{thm:channel-cost} gives vanishing error.
Below capacity, \cref{cor:half-sharp} and~\eqref{eq:channel-cost} give
a limiting error of one half. More generally, whenever the cost
equals the yield, the one-shot bounds imply convergence at
each fixed error strictly between zero and one half.

\begin{corollary}[Fixed-error reversibility]\label{cor:fixed}
Suppose that Alice and Bob have free forward symmetric side
channels~\eqref{eq:ss-channel}. Fix $\eps\in(0,1/2)$.
If a state $\rho_{AB}$ has equal entanglement cost~\eqref{eq:cost-state}
and distillable entanglement~\eqref{eq:distill-rates}, then its
one-shot quantities in~\eqref{eq:cost-state-one} and~\eqref{eq:yield-one}
satisfy
\begin{equation}\label{eq:fixed-state}
 \lim_{n\to\infty}\frac{\Cost{\eps}(\rho^{\otimes n})}{n}
 =\lim_{n\to\infty}\frac{\Yield{\eps}(\rho^{\otimes n})}{n}
 =\Ec(\rho)=\Dss(\rho).
\end{equation}
If a channel $\cN\colon A\to B$ has equal parallel entanglement
cost~\eqref{eq:cost-channel} and quantum capacity~\eqref{eq:distill-rates},
then its one-shot quantities in~\eqref{eq:cost-channel-one}
and~\eqref{eq:cap-one} satisfy
\begin{equation}\label{eq:fixed-channel}
 \lim_{n\to\infty}\frac{\Cost{\eps}(\cN^{\otimes n})}{n}
 =\lim_{n\to\infty}\frac{\Qyield{\eps}(\cN^{\otimes n})}{n}
 =\Ep(\cN)=\Qss(\cN).
\end{equation}
For degradable states and channels in~\eqref{eq:state-deg}
and~\eqref{eq:channel-deg}, the limits are the coherent informations
in~\eqref{eq:coherent-info} and~\eqref{eq:opt-info}, respectively.
For $\eps\in[1/2,1]$, the state preparation and parallel and sequential
simulation costs in~\eqref{eq:cost-state-one}, \eqref{eq:cost-channel-one},
and~\eqref{eq:seq-one} vanish, and both assisted yields
are unbounded, for every state and channel.
\end{corollary}
\begin{proof}
In either case, denote the common rate by $r$ and the one-shot cost
and yield for $n$ copies or uses by $C_n^\eps$ and $Y_n^\eps$,
respectively. Increasing the error tolerance can only decrease the
cost and increase the yield. The rate definitions thus imply that
for every $\eps\in(0,1/2)$,
\begin{equation}\label{eq:fixed-squeeze}
 \limsup_{n\to\infty}\frac{C_n^\eps}{n}
 \le r\le\liminf_{n\to\infty}\frac{Y_n^\eps}{n}.
\end{equation}
Set $\eps_1\coloneqq\eps$ and choose $\eps_2>0$ so that
$\eps_1+\eps_2<1/2$. Applying~\eqref{eq:second-law-state}
or~\eqref{eq:second-law-channel} with the two tolerances in both
orders gives
\begin{equation}
 Y_n^{\eps_2}\le C_n^{\eps_1}+O(1),\qquad
 Y_n^{\eps_1}\le C_n^{\eps_2}+O(1).
\end{equation}
The constants are independent of $n$. Divide by $n$ and apply
\eqref{eq:fixed-squeeze} at tolerance $\eps_2$. The first inequality
gives $\liminf_{n\to\infty} C_n^{\eps_1}/n\ge r$ and the second gives
$\limsup_{n\to\infty} Y_n^{\eps_1}/n\le r$. This proves both limits.
Equations~\eqref{eq:state-cost} and~\eqref{eq:channel-cost} give the
claims for degradable targets.

Taking $M=1$ in~\eqref{eq:universal-half-state} gives zero cost
at error one half. For the reverse task, Alice and Bob can ignore
the supplied state or channel. By~\eqref{eq:exact-yield} with $M=1$,
they can approximate a maximally entangled state of arbitrary
rank or an identity channel of arbitrary dimension at this error.
\end{proof}

The merging protocol in \cref{prop:uniform} can wait for all inputs.
For sequential simulation, Bob has to deliver each output before
the next input arrives. We return to this constraint in
Section~\ref{sec:examples}.
\section{Squashed entanglement and the cost of simulation}\label{sec:general-formation}
Suppose that the target has no degrading channel. How can Alice
prepare side information for Bob in this case? In
Sections~\ref{sec:states} and~\ref{sec:channels}, Alice applied an
isometric extension of the degrading channel to $B$. Here she
leaves $B$ alone and acts on a purifying system instead. The result
is a degradable extension of the target. Bob can discard the extra
system after the protocol.

The choice of extension determines how much entanglement Alice
and Bob spend. Optimizing this choice leads to squashed entanglement.
Oppenheim~\cite{Opp08} previously related squashed entanglement to
the quantum communication required for state transfer with freely
supplied side information.

\subsection{Preparing a bipartite state}
Let $\rho_{AB}$ be the state that Alice and Bob would like to prepare.
An extension of $\rho_{AB}$ is a state $\theta_{ABE}$ satisfying
$\Tr_E[\theta_{ABE}]=\rho_{AB}$. We show that for each extension,
half the conditional mutual information $I(A;B|E)_\theta$
in~\eqref{eq:cmi} is an achievable rate. The squashed entanglement
of $\rho_{AB}$ is defined as~\cite[Definition~1]{CW04}
\begin{equation}\label{eq:Esq-state}
 E_{\mathrm{sq}}(A;B)_\rho
 \coloneqq \tfrac12\inf_{\theta_{ABE}\, :\, \Tr_E[\theta_{ABE}]=\rho_{AB}}
 I(A;B|E)_\theta,
\end{equation}
where $E$ can have arbitrary finite dimension.

\begin{theorem}[Entanglement cost of a state]\label{thm:squashed-state-formation}
For every finite-dimensional state $\rho_{AB}$, the distillable entanglement
in~\eqref{eq:distill-rates} and entanglement cost in~\eqref{eq:cost-state},
both with free forward symmetric side channels~\eqref{eq:ss-channel},
satisfy
\begin{equation}\label{eq:squashed-state-formation}
 \Dss(\rho_{AB})\le\Ec(\rho_{AB})\le E_{\mathrm{sq}}(A;B)_\rho,
\end{equation}
where the squashed entanglement is defined in~\eqref{eq:Esq-state}.
\end{theorem}
\begin{proof}
The first inequality is the distillation bound in~\eqref{eq:reverse-cost-bounds}.
For the second, purify the extension $\theta_{ABE}$ in~\eqref{eq:Esq-state}
to $\psi_{ABEF}$. The systems $E$ and $F$ need not be isomorphic.
Let $S$ and $S'$ be copies of the direct sum
$E\oplus F$. We apply the symmetric isometry
$J\colon EF\to SS'$ from~\eqref{eq:squashed-symmetric-vector}. The resulting pure state vector
is defined as $\ket\Omega_{ABSS'}\coloneqq(I_{AB}\otimes J)\ket\psi_{ABEF}$.
Tracing out $S'$ eliminates the cross terms by orthogonality, so
\begin{equation}\label{eq:squashed-direct-sum}
 \Omega_{ABS}=\tfrac12\psi_{ABE}\oplus\tfrac12\psi_{ABF},
 \qquad \Omega_{AB}=\rho_{AB}.
\end{equation}
Ahmed and Smith~\cite{AS26} use a related direct sum in their
analysis of partially dephased Bell states.
Here the direct sum indicates that Bob can distinguish the systems
$E$ and $F$ by measuring which summand of $S$ he holds. Although
$E$ specifies the extension and $F$ purifies it, Bob receives either
one with probability $1/2$. Their dimensions can differ because they
occupy orthogonal subspaces of $S$. The
state $\Omega_{A:BS}$ is degradable in the sense of~\eqref{eq:state-deg}.
Indeed, Bob can discard $B$ and relabel $S$ as $S'$ because $J$ has
symmetric range. The coherent information of $\Omega_{A:BS}$ satisfies
\begin{align}
 \Ic{A}{BS}_\Omega
 &=H(BS)_\Omega-H(S')_\Omega=H(B|S)_\Omega\label{eq:squash-coherent}\\
 &=\tfrac12\big[H(B|E)_\psi+H(B|F)_\psi\big]\label{eq:squash-average}\\
 &=\tfrac12\big[H(B|E)_\psi-H(B|AE)_\psi\big]\label{eq:squash-dual}\\
 &=\tfrac12 I(A;B|E)_\theta.\label{eq:squashed-merging-identity}
\end{align}
Equation~\eqref{eq:squash-coherent} follows from purity and symmetry.
In~\eqref{eq:squash-average}, the one bit identifying the summand
in~\eqref{eq:squashed-direct-sum} cancels in the entropy difference.
Equation~\eqref{eq:squash-dual} follows from conditional entropy duality
for $\psi_{ABEF}$, since
$H(BF)-H(F)=H(AE)-H(ABE)$. The last equality uses
the symmetry in $A$ and $B$ of~\eqref{eq:cmi}, obtained by expanding the entropies.

There is a direct way to attain this rate. Alice prepares
$\ket\Omega_{ABSS'}$ locally and uses~\eqref{eq:ss-channel} as
in~\eqref{eq:local-preimage} to give Bob $S$. She merges $B$ with
Bob's $S$, treating $AS'$ as the reference. By~\eqref{eq:squash-coherent},
the merging rate equals the coherent information of the
degradable extension, which is nonnegative by~\eqref{eq:nonnegative-deg}.
This achieves the cost of $\Omega_{A:BS}$ in \cref{thm:state-cost}
at the rate in~\eqref{eq:squashed-merging-identity}. Bob discards $S$,
which cannot increase the trace distance. Taking the infimum
in~\eqref{eq:Esq-state} gives the second inequality.
\end{proof}

\subsection{Simulating a channel in parallel}
For a specified input, we can extend the joint state
of the reference and the channel output. Alice receives only
the input, and the simulation must succeed for every unknown input state.
How can she choose a single extension procedure? Let
$\phi_{RA}$ purify an input state $\sigma_A$, with $R\simeq A$.
The squashed entanglement of a channel $\cN\colon A\to B$ is defined
as~\cite[Definition~1]{TGW14}
\begin{equation}\label{eq:Esq-channel}
 E_{\mathrm{sq}}(\cN)\coloneqq
 \sup_{\sigma_A}E_{\mathrm{sq}}(R;B)_{(\id_R\otimes\cN)(\phi_{RA})}.
\end{equation}
Changing the purification amounts to a unitary on $R$ and leaves
the squashed entanglement unchanged.

\begin{theorem}[Parallel entanglement cost of a channel]\label{thm:squashed-channel-formation}
For every finite-dimensional channel $\cN\colon A\to B$, the quantum
capacity in~\eqref{eq:distill-rates} and parallel entanglement cost
in~\eqref{eq:cost-channel}, both with free forward
symmetric side channels~\eqref{eq:ss-channel}, satisfy
\begin{equation}\label{eq:squashed-channel-formation}
 \Qss(\cN)\le\Ep(\cN)\le E_{\mathrm{sq}}(\cN),
\end{equation}
where the squashed entanglement is defined in~\eqref{eq:Esq-channel}.
\end{theorem}
\begin{proof}
The first inequality is the capacity bound in~\eqref{eq:reverse-cost-bounds}.
For the second, let $U\colon A\to BE'$ dilate $\cN$ and let
$V\colon E'\to EF$ be an isometry. Keeping $E$ and discarding $F$ would
give an extension of the output state. Instead, we apply $J$
in~\eqref{eq:squashed-symmetric-vector} to the outputs of $V$,
with $S$ and $S'$ copies of $E\oplus F$.
The resulting isometry $W_V\colon A\to BSS'$ and channel
$\cN_V\colon A\to BS$ are defined as
\begin{equation}\label{eq:squash-dilation}
 W_V\coloneqq (I_B\otimes JV)U,\qquad
 \cN_V(\sigma_A)\coloneqq\Tr_{S'}[W_V\sigma_A W_V^\dagger].
\end{equation}
Discarding $S$ recovers $\cN$. Discarding $B$ recovers the complementary
channel after relabeling $S$ as $S'$, so $\cN_V$ is degradable by~\eqref{eq:channel-deg}.

For the input state $\sigma_A$, the state before applying $J$ is defined as
$\omega_{BEF}\coloneqq (I_B\otimes V)U\sigma_A U^\dagger(I_B\otimes V^\dagger)$.
By~\eqref{eq:squash-coherent}--\eqref{eq:squash-average} with $R$ in place of $A$,
the coherent information in~\eqref{eq:input-info} is
\begin{equation}\label{eq:squashing-channel-function}
 I_c(\sigma_A,\cN_V)=\tfrac12\big[H(B|E)_\omega+H(B|F)_\omega\big].
\end{equation}
This conditional entropy representation and its concavity in
$\sigma_A$ are due to Takeoka, Guha, and Wilde~\cite[Lemmas~4--5
and Corollary~6]{TGW14}. Indeed, $\omega$ depends linearly on
$\sigma_A$ and conditional entropy is concave.
In Appendix~\ref{app:minimax} we apply a minimax theorem to
distributions on a finite list of isometries. We implement the
average coherently by recording the index in both outputs. Thus for
each $\delta>0$ we obtain one $V$ for which~\eqref{eq:squashing-channel-function} is at most
$E_{\mathrm{sq}}(\cN)+\delta$ for every $\sigma_A$.

For this choice of $V$, Alice can use $W_V$ directly in
\cref{prop:uniform}, with $C=B$ and $\cR=\Tr_S$. She gives $S$ to
Bob, merges $B$, and Bob discards $S$. The conditional entropy
$H(B|S)_{\cN_V(\sigma_A)}$ equals $I_c(\sigma_A,\cN_V)$ by~\eqref{eq:squash-coherent}. Equivalently,
applying \cref{thm:channel-cost} to the degradable extension gives
\begin{equation}\label{eq:squash-rate}
 \Ep(\cN)\le\Ep(\cN_V)=I_c(\cN_V)
 \le E_{\mathrm{sq}}(\cN)+\delta.
\end{equation}
The second inequality in~\eqref{eq:squashed-channel-formation} follows
because $\delta$ is arbitrary.
\end{proof}

The infimum in~\eqref{eq:Esq-state} need not be attained in any
finite dimension. Ahmed and Smith~\cite[Theorem~2]{AS26} proved this
for the Choi state of the dephasing channel in~\eqref{eq:phase-def}
for $0<p<1/2$, with coherence parameter $1-2p$.
Neither achievability argument requires a minimizing extension.
For each positive integer $k$, choose an extension or isometry
whose rate is less than the bound plus $1/k$. Use the corresponding
sequence of merging protocols. Beyond some blocklength
$n_k$, its error is at most $1/k$ and its rate exceeds the bound by at
most $2/k$. Taking $n_k$ strictly increasing and using sequence $k$
for $n_k\le n<n_{k+1}$ achieves the bound in the asymptotic sense.

\subsection{Comparison with entanglement of formation}

How do the preceding rates compare with entanglement of formation?
For a state $\rho_{AB}$ and a channel $\cN\colon A\to B$, the
respective entanglements of formation are defined
as~\cite{BDSW96,BBCW13}
\begin{align}
 E_F(A;B)_\rho
 &\coloneqq\inf_{\{p_x,\psi^x\}}\sum_x p_x H(A)_{\psi^x},
 \label{eq:ef-state}\\
 E_F(\cN)&\coloneqq\sup_{\sigma_A}
 E_F(R;B)_{(\id_R\otimes\cN)(\phi_{RA})}.
 \label{eq:ef-channel}
\end{align}
The infimum is over pure-state ensembles satisfying
$\sum_x p_x\psi^x_{AB}=\rho_{AB}$, and $\phi_{RA}$ purifies
$\sigma_A$ as in~\eqref{eq:Esq-channel}.

For every such ensemble, consider the extension
$\theta_{ABX}\coloneqq\sum_x p_x\psi^x_{AB}\otimes\proj{x}_X$,
with orthogonal states on $X$. Since $X$ is classical and each
$\psi^x_{AB}$ is pure, we obtain~\cite[Proposition~5]{CW04}
\begin{equation}
 \tfrac12 I(A;B|X)_\theta
 =\tfrac12\sum_x p_x I(A;B)_{\psi^x}
 =\sum_x p_x H(A)_{\psi^x}.
\end{equation}
Here $I(A;B)$ denotes~\eqref{eq:cmi} with a trivial conditioning
system. Allowing all extensions in~\eqref{eq:Esq-state} can only
lower the infimum. Applying this observation first to a state and
then to all outputs in~\eqref{eq:ef-channel}, we conclude that
\begin{equation}\label{eq:ef-comparison}
 E_{\mathrm{sq}}(A;B)_\rho\le E_F(A;B)_\rho,\qquad
 E_{\mathrm{sq}}(\cN)\le E_F(\cN).
\end{equation}

Both inequalities can be strict. Let $\alpha_{RB}$ be the maximally
mixed state on the antisymmetric subspace of two qutrits. Both
marginals and the joint state are maximally mixed on supports of
dimension three. Using the trivial extension and the known value
of the entanglement of formation~\cite[Example~9]{CW04}, we find that
\begin{equation}\label{eq:antisymmetric}
 E_{\mathrm{sq}}(R;B)_\alpha\le\tfrac12 I(R;B)_\alpha
 =\tfrac12\logtwo 3<1=E_F(R;B)_\alpha .
\end{equation}

The same example works for channels. Let
$\ket{ij^-}\coloneqq(\ket{ij}-\ket{ji})/\sqrt2$. The totally
antisymmetric unit vector of three qutrits is defined as
\begin{equation}
 \ket{\Gamma}_{RBB'}\coloneqq\frac{1}{\sqrt3}
 \big(\ket1_R\ket{23^-}_{BB'}+\ket2_R\ket{31^-}_{BB'}
 +\ket3_R\ket{12^-}_{BB'}\big).
\end{equation}
Tracing out $R$ gives $\alpha_{BB'}$, and exchanging any two systems
only changes the sign of $\ket\Gamma$. Thus every two-qutrit marginal
is $\alpha$. Since $\Gamma_R=I_R/3$, there is an
isometry $U\colon A\to BB'$ such that
$\ket\Gamma=(I_R\otimes U)\ket{\Phi_3}_{RA}$. The channel
$\cN(\cdot)\coloneqq\Tr_{B'}[U(\cdot)U^\dagger]$ is the qutrit
Werner--Holevo channel~\cite[Eqs.~(69)--(70)]{Wilde18}. Its Choi state is
$\alpha$, so $E_F(\cN)\ge1$. The complementary channel has the same
Choi state. Thus, for every pure input $\phi_{RA}$, the output
$\omega_{RBB'}$ of the isometry satisfies $H(B)_\omega=H(B')_\omega$.
Using the trivial extension again, we find that
\begin{equation}
 2E_{\mathrm{sq}}(R;B)_\omega
 \le I(R;B)_\omega
 =H(R)_\omega+H(B)_\omega-H(B')_\omega
 \le\logtwo 3.
\end{equation}
Consequently $E_{\mathrm{sq}}(\cN)\le(\logtwo 3)/2< E_F(\cN)$.
These comparisons concern achievable rates. In this example both
targets can even be implemented exactly without initial entanglement
by \cref{thm:free}, since $\Gamma$ extends $\alpha$ and $\cN$ is
antidegradable.
\section{Examples and sequential simulation}\label{sec:examples}
Can Alice and Bob attain the parallel rate while delivering outputs sequentially? For both channels in
Figure~\ref{fig:phase}, all the work involving multiple uses can
take place before the first input arrives.

\subsection{Preparing the resource for teleportation}

Suppose that Alice and Bob can implement one use of a channel by
teleportation through its Choi state. They can first prepare the
resource states jointly and then use them one at a time.
The following reduction adapts the resource-state argument of~\cite{Wilde18}
to forward symmetric assistance.

\begin{theorem}[Simulation from a Choi state]\label{thm:choi}
Let $\cN\colon A\to B$ be a finite-dimensional channel admitting
an exact simulation from one copy of its normalized Choi state
$J_{\cN}$ in~\eqref{eq:choi-definition} by local operations and
forward classical communication. With forward symmetric side channels
\eqref{eq:ss-channel} also available, the costs in~\eqref{eq:cost-state}
and~\eqref{eq:cost-channel} satisfy
\begin{equation}\label{eq:choi-equality}
 \Es(\cN)=\Ep(\cN)=\Ec(J_\cN).
\end{equation}
For all integers $n,M\ge1$, the optimal errors with initial state
$\Phi_M$ in~\eqref{eq:maximally-entangled-state}, defined in
\eqref{eq:half-state-opt-error}--\eqref{eq:half-seq-opt-error}, satisfy
\begin{equation}\label{eq:choi-finite}
 \eps_{n,M}^{\mathrm{seq}}(\cN)=\eps_{n,M}^{\mathrm{par}}(\cN)
 =\eps_{n,M}(J_\cN).
\end{equation}
\end{theorem}
\begin{proof}
Fix an adaptive test. The given simulation used in each round,
together with the test, defines a channel from the initial resource
to the final state. With $J_\cN^{\otimes n}$ the final state is ideal.
By contractivity, the sequential error is thus at most the preparation
error, uniformly over tests. A sequential test can supply all preprepared
inputs in order and store every output. Thus the optimal parallel
error is at most the optimal sequential error. Finally, Alice
can send one share of each of $n$ locally prepared maximally entangled
states through a parallel simulator. This prepares $J_\cN^{\otimes n}$
within the parallel error by~\eqref{eq:diamond-error}. These
three transformations preserve feasibility at every tolerance, so
\begin{equation}\label{eq:choi-total}
 \Seq{n}{\eps}(\cN)=\Cost{\eps}(\cN^{\otimes n})=\Cost{\eps}(J_\cN^{\otimes n})
\end{equation}
for $\eps\in[0,1]$. Taking infima of errors gives~\eqref{eq:choi-finite},
and taking the limits in~\eqref{eq:cost-channel} gives~\eqref{eq:choi-equality}.
\end{proof}

\subsection{Dephasing and erasure}

For the dephasing channel in~\eqref{eq:phase-def}, every Pauli
correction in teleportation commutes or anticommutes with $Z$.
The sign disappears upon conjugation, so Bob can correct after the
noise. This gives the required simulation from $J_{\mathcal Z_p}$.
To compute its cost, define the two unit vectors
$\ket{e_i}\coloneqq\sqrt{1-p}\ket0+(-1)^i\sqrt p\ket1$, for $i=0,1$.
A purification of the Choi state is
\begin{equation}\label{eq:phase-choi}
 \ket{\psi}_{RBE}=\frac{1}{\sqrt2}\sum_{i=0}^1\ket i_R\ket i_B\ket{e_i}_E.
\end{equation}
Indeed, expanding in the basis of $E$ gives the Bell vectors
$(\ket{00}\pm\ket{11})/\sqrt2$ with respective amplitudes
$\sqrt{1-p}$ and $\sqrt p$. Bob can measure $B$
in the displayed basis and prepare $\ket{e_i}$, reproducing $\psi_{RE}$.
Thus the Choi state is degradable and has entropies $H(B)=1$ and
$H(RB)=H(E)=h_2(p)$. By~\eqref{eq:state-cost} and~\eqref{eq:choi-equality},
\begin{equation}\label{eq:phase-channel}
 \Es(\mathcal Z_p)=\Ep(\mathcal Z_p)=1-h_2(p).
\end{equation}

The erasure channel of input dimension $d\ge2$ and erasure probability
$p\in[0,1]$ is defined as
\begin{equation}\label{eq:erase-def}
 \mathcal E_p(T)\coloneqq(1-p)T+p\Tr[T]\proj{e},
\end{equation}
where $T$ acts on the input space, embedded orthogonally to the flag $\ket e$.
Teleportation corrections leave the erasure flag unchanged.
A dilation sends the input to Bob with amplitude $\sqrt{1-p}$
and to the environment with amplitude $\sqrt p$, giving the other
party the flag, as in~\eqref{eq:half-erase-encoding}.
For $p\le1/2$, Bob can simulate the environment by keeping a surviving
input with probability $p/(1-p)$ and otherwise returning the flag.
Applying this degrading map to Bob's share of the Choi state
establishes~\eqref{eq:state-deg}. Purity gives $H(RB)=H(E)$.
On the maximally mixed input, Bob and the environment have entropies
$h_2(p)+(1-p)\logtwo d$ and $h_2(p)+p\logtwo d$, respectively.
For $p\ge1/2$ the environment can simulate Bob by keeping a surviving
input with probability $(1-p)/p$. Thus \cref{thm:state-cost,thm:choi,thm:free} give
\begin{equation}\label{eq:erasure-channel}
 \Es(\mathcal E_p)=\Ep(\mathcal E_p)=\max\{1-2p,0\}\logtwo d.
\end{equation}
For $p\le1/2$ there is also a direct explanation of the saving. The identity
channel into the unerased subspace and the free half-erasure channel satisfy
\begin{equation}
 \mathcal E_p=(1-2p)\id+2p\,\mathcal E_{1/2}.
\end{equation}
Alice samples these alternatives independently before transmission and
teleports only in the first case. For every $\delta>0$, reserving
$\lceil n(1-2p+\delta)\rceil$ teleportations suffices except on an event of
vanishing probability by the law of large numbers. For every adaptive test, linearity in each channel use expresses the
ideal final state as an average over these same schedules. The
simulator reproduces each conditional state for which the reserve
suffices. Otherwise Bob returns fixed outputs. Convexity bounds the
error by the probability of exceeding the reserve.

\subsection{Reversible states beyond degradability}

The preceding decomposition suggests a state example in which both parties
can identify the component. For a finite probability distribution $(p_x)_x$
and orthonormal flags on $X$ and $Y$, the state is defined as
\begin{equation}\label{eq:flag-mixture}
 \omega_{AXBY}\coloneqq\sum_x p_x\rho^x_{AB}\otimes\proj{x}_X\otimes\proj{x}_Y.
\end{equation}
Suppose that each $\rho^x$ is degradable or exactly free. Let $e_x$
be its cost from \cref{thm:state-cost,thm:free}, respectively. In either
case $\Dss(\rho^x)=e_x$ by~\eqref{eq:reverse-cost-bounds} and~\eqref{eq:state-cost}.
Then
\begin{equation}\label{eq:flag-cost}
 \Ec(\omega_{AX:BY})=\Dss(\omega_{AX:BY})=\sum_xp_xe_x.
\end{equation}
Indeed, omit zero probabilities and fix $0<\delta<\min_x p_x$.
Alice can sample and send all the flags, preparing
$\lceil n(p_x+\delta)\rceil$ copies of each component at rate at most
$e_x+\delta$ per copy for large $n$. For distillation the parties
read the flags and use $\lfloor n(p_x-\delta)\rfloor$ copies of each
component at rate at least $\max\{e_x-\delta,0\}$. The required counts
suffice with probability tending to one. The parties discard excess copies and output a fixed state if a count
fails. Summing the errors over finitely many groups gives a vanishing
total error by the triangle inequality. Letting
$\delta$ decrease to zero and using~\eqref{eq:reverse-cost-bounds}
proves~\eqref{eq:flag-cost}.

For example, mix a Bell pair and $(I_A/2)\otimes\proj0_B$ with
equal probabilities and local flags. The cost is half an ebit.
The second component is free, yet in a purification its $A$ system
is maximally entangled with the environment. Conditioning on Alice's
second flag, no channel on Bob's fixed state can create that entanglement.
Thus the flagged state is not degradable.
\section{Conclusion}\label{sec:conclusion}
For the dephasing channel with phase-flip probability $1/4$, the
distillation rate of $1-h_2(1/4)\approx0.189$ ebits per use suffices
asymptotically to simulate the channel with forward symmetric assistance.
Alice and Bob can even deliver the outputs one at a time. For every degradable
channel, we established reversibility under parallel simulation.
For every degradable state, we identified the coherent information
as both the formation cost and the distillation rate.

For one state or one channel use, we determined the supremum of
yield minus cost over all finite dimensions. This supremum depends only on
the sum of the two errors. The error threshold of
one half also governs the asymptotic cost at fixed error. For pure
states, we derived a cost expansion with bounded remainder and the exponent
with which the error approaches one half below the entropy of
entanglement. For the auxiliary task of quantum channel merging, we
determined the cost with partial side information and proved an
exponential strong converse.

Is entanglement manipulation reversible for all states and channels
under this assistance? The bounds in~\eqref{eq:squashed-state-formation}
and~\eqref{eq:squashed-channel-formation} leave this question open.
A gap between the outer bounds alone would not establish irreversibility.
Even if reversibility fails, it would be interesting to determine whether
the cost admits a single-letter formula.

Can a sequential simulator attain the quantum capacity of every
degradable channel? The qubit amplitude damping channel in its
degradable range is a natural test case. For a general degradable channel,
how rapidly does the optimal simulation error approach one half below
capacity? Can one determine the second-order term for simulation at a
fixed error between zero and one half? The converse for merging
preserves an inaccessible share of the output. Determining whether
one can exploit the freedom to discard this share is one obstacle
to answering these questions.

\section*{Acknowledgments}
The author acknowledges support from the Cornell University School
of Electrical and Computer Engineering. The author thanks Hami Mehrabi
for helpful discussions.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT contributed substantially to this research.
In an extended exchange with the author, ChatGPT developed proofs
of the main results, including the preparation and simulation protocols
and the one-shot converses. The author proposed the questions, suggested
approaches, examined steps in the arguments, and requested simpler
proofs. ChatGPT also helped locate prior work, prepare figures, draft
and revise the manuscript, and conduct several rounds of internal
mathematical and editorial review. The author takes responsibility
for the contents of this paper.
\clearpage
\phantomsection

\clearpage
\appendix
\section{Converse for pure-state preparation}\label{app:pure}
Why do only the $M$ largest eigenvalues of $\psi_B$ enter
\cref{thm:pure-fidelity}? We first combine all the messages into one
system. This allows us to use the projector onto a single symmetric
subspace. We then bound the swap term in the projector by splitting
the eigenvalues just as in~\eqref{eq:schmidt-cutoff}.

\subsection{Combining all forward messages}\label{app:normal}
Since Bob sends no messages to Alice, he can postpone all his
operations until he has received every message. He then applies a
single decoding channel $\cR\colon QS\to B$, where $Q$ is his share
of $\Phi_M$ in~\eqref{eq:maximally-entangled-state} and $S$ contains
all received systems. Let $S'$ collect the environments of the
symmetric side channels. We include any classical message in both
$S$ and $S'$ by the encoding $\ket x\mapsto\ket x\ket x$.

Each received system and its environment have joint support in the
symmetric subspace by~\eqref{eq:ss-channel}. Alice's subsequent
operations act on neither system and thus preserve this support.
For a finite protocol we can pad message spaces to common dimensions
across outcomes and fill unused slots with identical pure states.
Exchanging $S$ and $S'$ exchanges all the pairs simultaneously.
Thus, for the symmetric projector $\Pi$ on $SS'$, the state $\omega$
before decoding and the final state $\sigma$ satisfy
\begin{equation}\label{eq:normal-state}
 \Pi\omega_{AQSS'}\Pi=\omega_{AQSS'},\qquad
 \sigma_{AB}=(\id_A\otimes\cR)(\omega_{AQS}),\qquad d_Q=M .
\end{equation}
We omit identity operators on systems on which a projector acts trivially.

For a task in which Alice has all inputs at the start, the same
argument combines the transmissions into one use of~\eqref{eq:ss-channel}.
Alice implements all the isometries locally and retains the pairs of
outputs. On their joint support she applies $W_{d_S}^\dagger$ to $SS'$
and sends the resulting system through $\cS_{d_S}$. This restores the
joint state, including its correlations with any reference, with $S$
now at Bob. In a parallel communication code Alice can also store
all the noisy channel inputs until she has completed this encoding.
This argument does not give a way to postpone transmissions in a
simulation with sequential delivery deadlines.

\subsection{Projecting onto the symmetric subspace}\label{app:pure-projectors}
Consider the test that accepts if the decoder's output together with
Alice's system passes the projection onto $\psi_{AB}$ in~\eqref{eq:schmidt}.
We bound its acceptance probability for every state in~\eqref{eq:normal-state}.
It suffices to treat $M<r$, since otherwise $p_M(\psi)=1$.

Let $V\colon QS\to BE$ be an isometric extension of $\cR$.
The map describing decoding followed by projection onto the target,
and the symmetric projector on $SS'$, are defined as
\begin{align}
 T&\coloneqq(\bra\psi_{AB}\otimes I_{ES'})(I_A\otimes V\otimes I_{S'}),
 \label{eq:testT}\\
 \Pi&\coloneqq\tfrac12(I_{SS'}+\swap_{SS'}).\label{eq:pure-projectors}
\end{align}
Using~\eqref{eq:normal-state}, we find that
\begin{align}
 \bra\psi\sigma_{AB}\ket\psi
 &=\Tr[\Pi T^\dagger T\Pi\omega]
 \le\lambda_{\max}(\Pi T^\dagger T\Pi)\\
 &=\lambda_{\max}(T\Pi T^\dagger)
 \le\tfrac12\big(1+\lambda_{\max}(T\swap_{SS'}T^\dagger)\big).
 \label{eq:pure-two-projections}
\end{align}
The first inequality bounds an expectation by the largest eigenvalue.
For the equality in the second line, recall that $X^\dagger X$ and
$XX^\dagger$ have the same largest eigenvalue. Here $X=T\Pi$ and
$\Pi^2=\Pi$.
The last inequality follows from~\eqref{eq:pure-projectors} and
$TT^\dagger\le I$, since $T$ is a contraction.

To estimate the swap term, we use the blocks of the decoding isometry,
defined as
\begin{equation}\label{eq:pure-blocks}
 V_{iq}\coloneqq(\bra i_B\otimes I_E)V(\ket q_Q\otimes I_S)
 \colon S\to E,\qquad 1\le i\le r,\quad 1\le q\le M .
\end{equation}
On input $\ket i_A\ket q_Q$, the map $T$ acts on $SS'$ as
$\sqrt{\lambda_i}(V_{iq}\otimes I_{S'})$. Since the swap acts trivially
on $AQ$, inserting the basis of $AQ$ gives
\begin{align}
 T\swap_{SS'}T^\dagger
 &=\sum_{i,q}\lambda_i D_{iq},\label{eq:swap-sum}\\
 D_{iq}&\coloneqq(V_{iq}\otimes I)\swap_{SS'}(V_{iq}^\dagger\otimes I)\\
 &=(I\otimes V_{iq}^\dagger)\swap_{EE'}(I\otimes V_{iq}).
 \label{eq:swap-reversal}
\end{align}
Here $E'\simeq E$ and we identify $S'$ with $S$. The two expressions
for $D_{iq}$ agree because both send $\ket e\ket s$ to
$V_{iq}\ket s\otimes V_{iq}^\dagger\ket e$.

The swap has eigenvalues in $\{-1,1\}$. Replacing the swap by the
identity in each expression for $D_{iq}$ in~\eqref{eq:swap-reversal}
gives the two upper bounds
\begin{equation}\label{eq:swap-bounds}
 D_{iq}\le V_{iq}V_{iq}^\dagger\otimes I,\qquad
 D_{iq}\le I\otimes V_{iq}^\dagger V_{iq}.
\end{equation}
The first bound is useful for summing over $q$, and the second for
summing over $i$. Indeed, taking diagonal blocks of $VV^\dagger\le I$
and $V^\dagger V=I$, respectively, gives
\begin{equation}\label{eq:pure-block-sums}
 \sum_{q=1}^M V_{iq}V_{iq}^\dagger\le I_E,\qquad
 \sum_{i=1}^r V_{iq}^\dagger V_{iq}\le I_S .
\end{equation}
In the second sum we omitted any basis vectors of $B$ outside the
Schmidt support.

As in~\eqref{eq:schmidt-cutoff}, set $t\coloneqq\lambda_M$.
We split each $\lambda_i$ into the excess over $t$, if any, and
$\min\{\lambda_i,t\}$. Applying the respective bounds
in~\eqref{eq:swap-bounds} to these nonnegative coefficients gives
\begin{align}
 T\swap_{SS'}T^\dagger
 &=\sum_{i=1}^M(\lambda_i-t)\sum_q D_{iq}
   +\sum_q\sum_i\min\{\lambda_i,t\}D_{iq}\\
 &\le\sum_{i=1}^M(\lambda_i-t)I
   +t\sum_{q=1}^M I
 =p_M(\psi)I .
\end{align}
In the last line we used~\eqref{eq:pure-block-sums}, together with
$\min\{\lambda_i,t\}V_{iq}^\dagger V_{iq}\le tV_{iq}^\dagger V_{iq}$.
Substitution into~\eqref{eq:pure-two-projections} proves the converse
in \cref{thm:pure-fidelity}.
\section{Quantum channel merging with partial side information}\label{app:merging}

We prove both bounds of \cref{thm:partial}. First, we show how
Alice can use a single projective measurement to transfer her share
of a pure state to Bob. Applying this result to a suitable purification allows us
to handle inputs entangled across all channel uses. For the converse,
it suffices to test the protocol on a product input.

\subsection{How much entanglement does Alice need at the start?}

Suppose that Alice holds $C$, Bob holds $S$, and $R$ purifies their state.
Conditioned on a rank-one measurement outcome at Alice, the state of
Bob and $R$ is pure. If the outcome reveals little about $R$, Bob
thus holds a purification of a state close to the original state of $R$. This is the decoupling argument for state
merging~\cite{HOW07,DBWR14}. Alice takes the Fourier transform of an
eigenbasis of her marginal state to make every outcome equally likely.
By choosing the phases of the eigenvectors before this transform, she
can also keep the conditional states of $R$ close to its original
state on average.

\begin{lemma}[State merging with one projective measurement]\label{lem:merging-initial}
Let $\psi_{CSR}$ be a finite-dimensional pure state with $C$ at Alice,
$S$ at Bob, and $R$ inaccessible. Suppose that for a state $\sigma_R$
and a number $t>0$,
\begin{equation}\label{eq:merge-order}
 \psi_{CR}\le t I_C\otimes\sigma_R .
\end{equation}
For every integer $K\ge1$, Alice and Bob can approximately transfer
$C$ to Bob
using the state $\Phi_K$ in~\eqref{eq:maximally-entangled-state},
local operations, and one forward classical message. Alice measures
$C$ and her share of $\Phi_K$ in an orthonormal basis and sends the
outcome to Bob. The $D\coloneqq d_C K$ outcomes are equally likely.
Define $\delta\coloneqq t/K-1/D$. For the merged state $\omega$ and ideal state $\psi$, including $R$,
the squared fidelity and normalized trace distance in~\eqref{eq:errors} satisfy
\begin{equation}\label{eq:merge-strong}
 F(\omega,\psi)\ge\frac{1}{1+\delta},
 \qquad \tfrac12\norm{\omega-\psi}_1\le\sqrt{\frac{\delta}{1+\delta}}\le\sqrt{t/K}.
\end{equation}
\end{lemma}
\begin{proof}
Write $A_0$ for Alice's share of $\Phi_K$ and set $T\coloneqq CA_0$.
The marginal state before measurement satisfies
\begin{equation}\label{eq:merge-gamma}
 \gamma_{TR}\coloneqq\psi_{CR}\otimes I_{A_0}/K
 \le(t/K) I_T\otimes\sigma_R
\end{equation}
by~\eqref{eq:merge-order}. Taking the trace gives $1\le Dt/K$, so $\delta\ge0$.
We take inverses on the support of $\rho\coloneqq\psi_R$. Each
conditional state of $R$ with positive probability is supported there
because their average is $\rho$.

\emph{Alice's measurement.}
Fix an eigenbasis $(\ket j)_{j=0}^{D-1}$ of $\gamma_T$.
For phases $z_j$ of modulus one and $\zeta\coloneqq e^{2\pi i/D}$,
Alice measures in the basis
\begin{equation}\label{eq:phase-measurement}
 \ket{u_m}\coloneqq\frac{1}{\sqrt D}\sum_{j=0}^{D-1}z_j\zeta^{jm}\ket j,
 \qquad m\in\{0,\ldots,D-1\}.
\end{equation}
Multiplication by the diagonal unitary with entries $z_j$ preserves
orthonormality of the Fourier basis. Since each squared coefficient
is $1/D$, the outcome probability is $\bra{u_m}\gamma_T\ket{u_m}=1/D$.
The conditional state on $R$ is $\alpha_m\coloneqq D\bra{u_m}\gamma_{TR}\ket{u_m}$.

\emph{Bob's decoding.}
Given $m$, Bob holds a purification of $\alpha_m$ on $S$ and his share
of $\Phi_K$. By Uhlmann's theorem~\cite[Theorem~9.2.1]{WildeBook},
he can apply an isometry attaining squared overlap $F(\alpha_m,\rho)$
with $\ket\psi$ tensored with an auxiliary vector. He can enlarge the
auxiliary system as needed. Discarding it cannot decrease fidelity.
Since the ideal state is pure, its squared fidelity with the merged
state is at least the average of $F(\alpha_m,\rho)$.

To bound this average, set $B\coloneqq\rho^{1/2}$ and
$A_m\coloneqq\rho^{-1/4}\alpha_m\rho^{-1/4}$. Since
$\Tr[A_m B]=\Tr[B^2]=1$, the quantity $\Tr[A_m^2]=1+\Tr[(A_m-B)^2]$
measures how close $A_m$ is to $B$. We use
\begin{equation}\label{eq:merge-collision}
 F(\alpha_m,\rho)\ge 1/\Tr[A_m^2].
\end{equation}
This is the comparison of the sandwiched R\'enyi divergences of
orders $1/2$ and $2$~\cite[Theorem~7]{MLDSFT13}. We give a direct
proof. Write $A=A_m$. Since $B^{1/2}AB^{1/2}=\alpha_m$,
we have $\Tr[AB]=1$ and
$\sqrt{F(\alpha_m,\rho)}=\norm{A^{1/2}B^{3/2}}_1$ by~\eqref{eq:errors}.
Indeed, the product inside the norm has squared absolute value
$B\alpha_m B$. Two applications of Cauchy--Schwarz give
\begin{align}
 1=\Tr[AB]^2
 &\le \Tr[A^{1/2}B^{3/2}]\Tr[A^{3/2}B^{1/2}]\\
 &\le \sqrt{F(\alpha_m,\rho)}\sqrt{\Tr[A^2]} .
\end{align}
First use $A^{1/4}B^{3/4}$ and $A^{3/4}B^{1/4}$ in the Hilbert--Schmidt
inner product. Then bound the first trace by the trace norm and use
$A$ and $A^{1/2}B^{1/2}$ for the second trace.
This proves~\eqref{eq:merge-collision}. By convexity of $x\mapsto 1/x$,
\begin{equation}\label{eq:merge-criterion}
 F(\omega,\psi)\ge \frac1D\sum_m\frac{1}{\Tr[A_m^2]}
 \ge\frac{1}{Q(z)},\qquad Q(z)\coloneqq\frac1D\sum_m\Tr[A_m^2].
\end{equation}

\emph{Choosing the phases.}
We show that one choice works for the average over all outcomes.
Define the positive semidefinite operator $G$ and its blocks as
\begin{equation}\label{eq:merge-block}
 G\coloneqq(I_T\otimes\rho^{-1/4})\gamma_{TR}(I_T\otimes\rho^{-1/4}),
 \qquad G_{jk}\coloneqq\bra jG\ket k .
\end{equation}
Since $\Tr_T[G]=B$, expanding~\eqref{eq:phase-measurement} gives
\begin{equation}\label{eq:merge-deviation}
 A_m=B+\sum_{j\ne k}\bar z_jz_k\zeta^{m(k-j)}G_{jk}.
\end{equation}
Choose the phases independently and uniformly from the three cube
roots of unity. Both $\mathbb E[z_j]$ and $\mathbb E[z_j^2]$ vanish.
Thus, in the square of~\eqref{eq:merge-deviation}, the only term
that pairs with $(j,k)$ for $j\ne k$ and survives averaging is $(k,j)$.
The two Fourier factors cancel. Using $\Tr[B^2]=1$, we find that
\begin{align}
 \mathbb E_z[Q(z)]
 &=1+\sum_{j\ne k}\Tr[G_{jk}G_{kj}]\\
 &=1+\Tr[G^2]-\sum_j\Tr[G_{jj}^2]
 \le 1+t/K-1/D .\label{eq:merge-weight}
\end{align}
Indeed, Cauchy--Schwarz gives $D\sum_j\Tr[G_{jj}^2]\ge
\Tr[(\sum_j G_{jj})^2]=1$. To bound $\Tr[G^2]$, conjugate
\eqref{eq:merge-gamma} by $I_T\otimes\rho^{-1/4}$ and take the trace
against $G$. Since $\Tr_T[G]=B$,
\begin{equation}
 \Tr[G^2]\le(t/K)\Tr[B\rho^{-1/4}\sigma_R\rho^{-1/4}]\le t/K.
\end{equation}
The last trace is the weight of $\sigma_R$ on the support of $\rho$.

Fix a phase vector with $Q(z)\le\mathbb E_z[Q(z)]$ before the
protocol begins. Alice sends only $m$. Equations~\eqref{eq:merge-criterion}
and~\eqref{eq:merge-weight} give the fidelity bound in~\eqref{eq:merge-strong}.
The sine distance in~\eqref{eq:errors} bounds the normalized trace
distance from above, and
$1-F(\omega,\psi)\le\delta/(1+\delta)$.
\end{proof}

Four-wise independence suffices for~\eqref{eq:merge-weight} because
each term in the expansion of $Q(z)$ contains at most four phases.
We can select the phases deterministically. Starting with independent
phases, fix each successive phase to minimize the conditional average of
$Q(z)$ over the remaining phases. The three candidate averages have mean
equal to the current average, so this procedure never increases it.
To evaluate each average, substitute~\eqref{eq:merge-deviation}
into~\eqref{eq:merge-criterion}. Drop every term in which an unfixed
phase has nonzero net exponent, necessarily $\pm1$ or $\pm2$.
The expansion has polynomially many terms in $D$. This observation
concerns the number of terms, and $D$ itself can grow exponentially
with the blocklength. Thus the phases
need never be communicated. In fact, the $D$ outcomes in
\cref{lem:merging-initial} are the minimum possible for a
rank-one measurement on a $D$-dimensional system. Indeed, the
rank-one effects sum to the identity, which has rank $D$.

\subsection{Preserving a purification of a mixture}

In their proof of universal quantum state merging, Bjelakovi\'c,
Boche, and Jan{\ss}en~\cite[Eqs.~(15)--(16) and Lemma~3]{BBJ13}
merge a purification of a uniform mixture. Here we allow arbitrary
probabilities, an ensemble that can vary with the blocklength, and
we bound the initial Schmidt rank.

Why keep the label coherent? Suppose that $S$ is trivial and $C$
is in one of $L$ equiprobable orthogonal pure states. If the label
were known, Bob could prepare the corresponding state locally.
A purification of the mixture is maximally entangled with a reference
of dimension $L$. Transferring this entanglement to Bob exactly
requires at least $\logtwo L$ initial ebits, since local operations
and classical communication cannot increase the Schmidt rank across
the cut separating Bob from everyone else. The term $\logtwo L$
in the next bound accounts for this possibility.

Let $(p_j)_{j=1}^{L}$ be a probability distribution, and let $\theta_{j,CS}$ be states on fixed systems $CS$. Choose purifications $\theta_{j,CSR}$ with $d_R=d_Cd_S$. The state to be merged, its purification with label $J$, and the maximum conditional entropy in~\eqref{eq:cond-entropy} are defined as
\begin{align}
 \theta_{C^nS^n}&\coloneqq\sum_{j=1}^L p_j\theta_{j,CS}^{\otimes n},
 &\ket\Theta&\coloneqq\sum_{j=1}^L\sqrt{p_j}\ket{\theta_j}_{CSR}^{\otimes n}\ket j_J,
 \label{eq:merging-mixture}\\
 q&\coloneqq\max_j H(C|S)_{\theta_j}.\label{eq:mix-q}
\end{align}

\begin{lemma}[Merging a mixture of product states]\label{lem:mixture}
Let $n,L$ be positive integers. Alice holds $C^n$, Bob holds $S^n$,
and their state is a mixture of $L$ product states as
in~\eqref{eq:merging-mixture}. Let $q$ denote the largest conditional
entropy~\eqref{eq:cond-entropy} of a component, as in~\eqref{eq:mix-q}.
For every $a>0$, the error parameter is defined as $\eps_n\coloneqq(n+1)^{-a}$.
For all sufficiently large $n$, they can merge $C^n$ using
$\Phi_{K_n}$ in~\eqref{eq:maximally-entangled-state} and forward
classical communication with
\begin{equation}\label{eq:merging-product}
 \logtwo K_n\le\max\{0,nq+2b\sqrt{n\logtwo(n+1)}+\logtwo L+2\logtwo(1/\eps_n)+2\}.
\end{equation}
The normalized trace distance~\eqref{eq:errors} from the ideal state,
including the reference for every purification, is at most $3\eps_n$.
The constant $b>0$ and the minimum blocklength depend only on
$a,d_C,d_S$. The states, probabilities, and $L$ may depend on $n$.
\end{lemma}
\begin{proof}
We first explain how the conditional entropy arises. For each
purification $\theta_{j,CSR}$, the typical rank of $R^n$ is about $2^{nH(CS)}$.
The largest typical eigenvalue on $C^nR^n$ is about $2^{-nH(S)}$.
Their product gives the factor $2^{nH(C|S)}$ in~\eqref{eq:merge-order}.
The projections below serve only to prove this estimate.

For each $j$, project $R^n$ and $S^n$ onto their respective entropy-typical subspaces. Specifically, for $U=R,S$, the projector $\Pi_{j,U}$ selects eigenvectors of $\theta_{j,U}^{\otimes n}$ whose eigenvalues belong to the interval below. For a constant $b>0$, the interval and tolerance are defined as
\begin{equation}\label{eq:merge-window}
 \left[2^{-n[H(U)_{\theta_j}+\delta_n]},2^{-n[H(U)_{\theta_j}-\delta_n]}\right],
 \qquad \delta_n\coloneqq b\sqrt{\logtwo(n+1)/n}.
\end{equation}
We can choose $b>0$ depending only on $a,d_C,d_S$ so that each projector succeeds with probability at least $1-\eps_n^2/2$, uniformly in $j$.

To verify uniformity, draw a positive eigenvalue $\lambda$ with probability $\lambda$, counting multiplicities. For the centered random variable $Y\coloneqq-\logtwo\lambda-H(U)_{\theta_j}$, the moment generating function $m(s)\coloneqq\mathbb E[2^{sY}]$ satisfies $m(0)=1$ and $m'(0)=0$. For $|s|\le1/2$, its second derivative is bounded by a dimension-dependent constant, since $H(U)_{\theta_j}\le\logtwo d_U$ and $x^{1/2}(1+\logtwo^2 x)$ is bounded on $(0,1]$. Thus $m(s)\le2^{c s^2}$ for some $c>0$ depending only on the dimensions. For independent copies $Y_1,\dots,Y_n$, Markov's inequality for each sign of the sum gives, at $s=\delta_n/(2c)\le1/2$ for all sufficiently large $n$,
\begin{equation}
 \Pr\!\left\{\left|\sum_{i=1}^nY_i\right|>n\delta_n\right\}
 \le 2\cdot 2^{n(cs^2-s\delta_n)}=2\cdot 2^{-n\delta_n^2/(4c)}\le\eps_n^2/2
\end{equation}
upon choosing $b^2/(4c)>2a$. This is the probability of falling outside~\eqref{eq:merge-window}.

Let $\widetilde\theta_j$ be the normalized projection of $\ket{\theta_j}^{\otimes n}$ by $\Pi_{j,R}\otimes\Pi_{j,S}$. The joint success probability is at least $1-\eps_n^2$ by commutativity and the union bound. By the Schmidt decomposition across $C^nR^n:S^n$, projecting $S^n$ first bounds the largest eigenvalue on $C^nR^n$ by the upper endpoint in~\eqref{eq:merge-window}. Projecting $R^n$ then restricts its support before normalization. With $\sigma_j\coloneqq\Pi_{j,R}/\Tr[\Pi_{j,R}]$, we obtain
\begin{align}
 \widetilde\theta_{j,C^nR^n}
 &\le\frac{2^{-n[H(S)_{\theta_j}-\delta_n]}}{1-\eps_n^2}
 I_{C^n}\otimes\Pi_{j,R}\\
 &\le 2\cdot 2^{n(q+2\delta_n)} I_{C^n}\otimes\sigma_j.
\end{align}
Indeed, the lower endpoint in~\eqref{eq:merge-window} gives $\Tr[\Pi_{j,R}]\le2^{n[H(R)_{\theta_j}+\delta_n]}$, purity gives $H(R)_{\theta_j}=H(CS)_{\theta_j}$, and $\eps_n^2\le1/2$ eventually.

Replace each vector in~\eqref{eq:merging-mixture} by its normalized projection to obtain $\ket{\widetilde\Theta}$. Its overlap with $\ket\Theta$ is at least $\sqrt{1-\eps_n^2}$, by averaging the individual overlaps. Pinching in the label basis, i.e., removing the off-diagonal blocks of $J$, gives the bounds
\begin{align}
 \widetilde\Theta_{C^nR^nJ}
 &\le L\sum_j p_j\widetilde\theta_{j,C^nR^n}\otimes\proj j_J\\
 &\le 2L\,2^{n(q+2\delta_n)} I_{C^n}\otimes\sum_j p_j\sigma_j\otimes\proj j_J.
\end{align}
The first inequality follows by writing the pinching map as the average over powers $0,\dots,L-1$ of the conjugation by $\sum_{j=1}^Le^{2\pi i j/L}\proj{j}_J$. Keeping only the identity term gives the inequality. Neither the projections nor the pinching is part of the protocol.

Apply \cref{lem:merging-initial} to $\widetilde\Theta$ with reference $R^nJ$ and initial rank
\begin{equation}\label{eq:merge-mixture-rank}
 K_n\coloneqq\left\lceil 2L\,2^{n(q+2\delta_n)}\eps_n^{-2}\right\rceil.
\end{equation}
The bound $\sqrt{t/K_n}$ in~\eqref{eq:merge-strong} is at most
$\eps_n$ for $t=2L\,2^{n(q+2\delta_n)}$. Alice sends one of
$d_C^n K_n$ outcomes. The measurement basis is fixed for the entire projected
state $\widetilde\Theta$, so neither party needs the label $j$.
On the original state the outcomes need not be uniform. By contractivity and the triangle inequality, using the same protocol on $\Theta$ costs at most $2\eps_n$ more in normalized trace distance, once at the input and once at the ideal output. By uniqueness of purification, the bound holds for every purification of $\theta_{C^nS^n}$, since the protocol acts trivially on its reference. If the argument of the ceiling in~\eqref{eq:merge-mixture-rank}
is at most one, then $K_n=1$. Otherwise, rounding up at most
doubles the argument. Substituting $\delta_n$ from~\eqref{eq:merge-window}
gives~\eqref{eq:merging-product} in both cases.
\end{proof}

In particular, $L=1$ and $\theta_{1,CS}=\Omega_{CS}$ in~\eqref{eq:omega} give the bound used in \cref{thm:state-cost}.

\subsection{From a single test state to all channel inputs}

The source in \cref{thm:partial} can entangle the inputs across
all $n$ uses. Following~\cite{CKR09,BBCW13,GW21}, we first design
a protocol for one test state. Permuting the available systems gives
a permutation-covariant channel. The postselection theorem then
bounds the worst-case error by a polynomial factor times the error
on a purification of one mixture. We choose the latter error small
enough to absorb this factor.

\begin{proof}[Proof of achievability in \cref{thm:partial}]
Let $W\colon A\to CSS'$ be an arbitrary isometry and let
$\cW(\cdot)\coloneqq W(\cdot)W^\dagger$. Set $d\coloneqq d_A$
and let $A'\simeq A$. The de Finetti input state is defined as
\begin{equation}\label{eq:definetti}
 \zeta_{A^n}\coloneqq\Tr_{(A')^n}\!\left[
 \int\proj{\phi}_{AA'}^{\otimes n}\,d\phi\right],
\end{equation}
where $d\phi$ denotes normalized Haar measure on pure states of
$AA'$. We use the dimension of the symmetric subspace of
$(AA')^{\otimes n}$, given by
\begin{equation}\label{eq:g-factor}
 g_{n,d}\coloneqq\binom{n+d^2-1}{n}\le(n+1)^{d^2-1}.
\end{equation}
Indeed, the occupation numbers of $d^2$ basis states specify
a symmetric basis vector. They sum to $n$, so the first $d^2-1$
determine the last one.

Every integrand in~\eqref{eq:definetti} is supported on this
symmetric subspace. The trace-one Hermitian operators on the
subspace form a real affine space of dimension $g_{n,d}^2-1$.
By compactness and Carath\'eodory's theorem, the integral is
a convex combination of at most $g_{n,d}^2$ pure tensor powers.
Tracing out $(A')^n$ gives
\begin{equation}\label{eq:finite-definetti}
 \zeta_{A^n}=\sum_{j=1}^{L}p_j\sigma_{j,A}^{\otimes n},
 \qquad L\le g_{n,d}^2
\end{equation}
for some probability distribution $(p_j)_j$ and states $\sigma_{j,A}$.

\emph{Merging the test state.}
Fix a purification $\zeta_{A^nR_0}$ of~\eqref{eq:definetti}.
After the source applies $\cW^{\otimes n}$, the marginal state on
$C^nS^n$ is the mixture in~\eqref{eq:merging-mixture} with
\begin{equation}
 \theta_{j,CS}\coloneqq(\Tr_{S'}\circ\cW)(\sigma_{j,A}).
\end{equation}
Its purifying system is $R_0(S')^n$. Thus \cref{lem:mixture}
applies with the \emph{entire} inaccessible system as the reference.
Each conditional entropy is at most $h_W$ in~\eqref{eq:partial-rate}.
Take $a=d^2+2$ and $\eps_n=(n+1)^{-a}$ in~\eqref{eq:merging-product}.
Since $\logtwo L\le 2\logtwo g_{n,d}=O(\logtwo n)$,
we obtain the bound on $\logtwo K_n$ in~\eqref{eq:partial-achieve}.

Let $\mathcal L_0$ denote the resulting transfer from Alice and Bob
to Bob alone. We define the channel from the input to all output
systems, including $(S')^n$, as
\begin{equation}\label{eq:merge-test-channel}
 \mathcal M_0\coloneqq(\mathcal L_0\otimes\id_{(S')^n})\circ\cW^{\otimes n}.
\end{equation}
By \cref{lem:mixture}, the error on the test state satisfies
\begin{equation}\label{eq:merge-test-error}
 \tfrac12\norm{[(\mathcal M_0-\cW^{\otimes n})\otimes\id_{R_0}]
                (\zeta_{A^nR_0})}_1\le 3\eps_n .
\end{equation}

\emph{Permuting the available systems.}
Alice chooses a permutation $\pi$ uniformly at random and tells
Bob her choice. They apply the same permutation to $C^n$ and $S^n$,
respectively, and perform $\mathcal L_0$. Bob then undoes both
permutations. Writing $\mathcal P_\pi^U$ for the channel permuting
the $n$ copies of a system $U$, the transfer channel is thus
\begin{equation}\label{eq:merge-sym-channel}
 \mathcal L\coloneqq\frac{1}{n!}\sum_\pi
 (\mathcal P_\pi^{CS})^{-1}\circ\mathcal L_0\circ\mathcal P_\pi^{CS}.
\end{equation}
The resulting channel on all outputs has the equivalent expression
\begin{align}
 \mathcal M
 &\coloneqq(\mathcal L\otimes\id_{(S')^n})\circ\cW^{\otimes n}\\
 &=\frac{1}{n!}\sum_\pi(\mathcal P_\pi^{CSS'})^{-1}
       \circ\mathcal M_0\circ\mathcal P_\pi^A .
 \label{eq:merge-covariant}
\end{align}
Indeed, $\cW^{\otimes n}\circ\mathcal P_\pi^A
=\mathcal P_\pi^{CSS'}\circ\cW^{\otimes n}$. Substituting this
identity on the right of~\eqref{eq:merge-covariant}, the two
permutations of $(S')^n$ cancel because $\mathcal L_0$ acts on
$C^nS^n$ alone. This equality explains why Alice and Bob need
access to neither $A^n$ nor $(S')^n$.

Since $\zeta_{A^n}$ is permutation invariant, permuting $A^n$
in its purification amounts to a unitary on $R_0$. This unitary
commutes with the action of both channels in~\eqref{eq:merge-test-error}.
The inverse permutation on $C^nS^n(S')^n$ preserves trace distance
and restores the ideal output. Thus every summand
in~\eqref{eq:merge-covariant} obeys the same bound as $\mathcal M_0$
in~\eqref{eq:merge-test-error}. By convexity, so does $\mathcal M$.

\emph{Bounding the error on every input.}
Reindexing the sum in~\eqref{eq:merge-covariant} gives permutation
covariance of the difference $\Delta\coloneqq\mathcal M-\cW^{\otimes n}$,
in the sense that
\begin{equation}
 \Delta\circ\mathcal P_\pi^A=\mathcal P_\pi^{CSS'}\circ\Delta
\end{equation}
for every permutation $\pi$. The postselection
theorem~\cite[Theorem~1]{CKR09} then gives
\begin{align}
 e_n(\mathcal L,W)=\tfrac12\norm{\Delta}_\diamond
 &\le \tfrac{g_{n,d}}{2}
 \norm{(\Delta\otimes\id_{R_0})(\zeta_{A^nR_0})}_1\\
 &\le 3g_{n,d}\eps_n\le3(n+1)^{-3}.\label{eq:postselection-error}
\end{align}
The last inequality follows from~\eqref{eq:g-factor} and our choice
of $a$.

\emph{Classical communication.}
It remains to reduce the number of bits needed to specify $\pi$.
Each summand in~\eqref{eq:merge-sym-channel} is a channel with input
and output dimensions $(d_Cd_S)^n$. Its normalized Choi state
in~\eqref{eq:choi-definition} belongs to an affine space of dimension
at most $(d_Cd_S)^{4n}-1$. By Carath\'eodory's theorem, there is a
distribution on at most $(d_Cd_S)^{4n}$ permutations with exactly
the same average Choi state and hence the same channel $\mathcal L$.
Alice can sample from this distribution and send the index and
measurement outcome together. Bob can wait until he receives both
before permuting $S^n$, since Alice's measurement acts only on her
systems. The number of bits is at most
$\lceil\logtwo[(d_Cd_S)^{4n}d_C^nK_n]\rceil=O(n)$,
as claimed in \cref{thm:partial}.
\end{proof}

\subsection{Strong converse for quantum channel merging}\label{app:partial-converse}

To prove~\eqref{eq:partial-converse}, we let Bob wait for Alice's
entire message before decoding. We bound the fidelity attainable
for each message and then average over the messages.

\begin{proof}[Proof of the converse bound in \cref{thm:partial}]
Fix an input state $\sigma_A$, a purification $\phi_{RA}$, and
$\theta_{CSS'}=\cW(\sigma_A)$. For input $\phi_{RA}^{\otimes n}$,
the ideal state $\psi_{TY}$ is pure, with
$T\coloneqq R^n(S')^n$ and $Y\coloneqq C^nS^n$. Bob initially holds
$Z\coloneqq S^n B_0$, where $B_0$ is his share of $\Phi_K$.
His initial state is $\tau_Z\coloneqq\theta_S^{\otimes n}\otimes I_{B_0}/K$.

Alice's operations amount to a measurement of $C^n$ and her share
of $\Phi_K$ because all communication is forward and she keeps no
output. We can decompose each measurement effect into rank-one
effects and let Bob ignore the extra index. For a refined outcome
$m$ of probability $p_m>0$, the conditional state $\eta^m_{TZ}$
is pure. Averaging leaves Bob's initial state unchanged, so that
$\sum_m p_m\eta^m_Z=\tau_Z$.

Let $\omega^m_{TY}$ be the state after Bob decodes and let
$\omega\coloneqq\sum_m p_m\omega^m$. Testing with the projector
$\psi_{TY}$ and using~\eqref{eq:partial-error} gives
\begin{align}
 1-e_n(\mathcal L,W)
 &\le \Tr[\psi_{TY}\omega_{TY}]
 =\sum_m p_m F(\psi_{TY},\omega^m_{TY})\\
 &\le\sum_m p_m F(\psi_T,\eta^m_T).
 \label{eq:partial-conditional}
\end{align}
The last inequality follows from monotonicity of fidelity under
partial trace and the fact that Bob's decoder leaves $T$ unchanged.

For a positive semidefinite operator $X$ and $\gamma>0$, define
$f_\gamma(X)\coloneqq(\Tr[X^\gamma])^{1/\gamma}$.
We use the fidelity bound of van Dam and Hayden~\cite[Lemma~4.5]{vDH02}
with $\alpha>1$ and $\beta=\alpha/(2\alpha-1)$ in the form
\begin{equation}\label{eq:partial-holder}
 F(\psi_T,\eta^m_T)
 =\norm{\sqrt{\psi_T}\sqrt{\eta^m_T}}_1^2
 \le f_\alpha(\psi_T)f_\beta(\eta^m_T)
 = f_\alpha(\theta_{CS}^{\otimes n}) f_\beta(\eta^m_Z).
\end{equation}
For the inequality, measure both states in an eigenbasis of
$\eta^m_T$. Let $q_i$ and $\lambda_i$ be the resulting probabilities
for $\psi_T$ and $\eta^m_T$, respectively. By monotonicity of
fidelity and H\"older's inequality with $1/(2\alpha)+1/(2\beta)=1$,
\begin{equation}
 F(\psi_T,\eta^m_T)
 \le\left(\sum_i\sqrt{q_i\lambda_i}\right)^2
 \le\left(\sum_i q_i^\alpha\right)^{1/\alpha}
     \left(\sum_i\lambda_i^\beta\right)^{1/\beta}.
\end{equation}
Each $q_i$ is a diagonal entry of $\psi_T$. By convexity of
$x^\alpha$, $q_i^\alpha\le\bra i\psi_T^\alpha\ket i$.
Summing gives $\sum_i q_i^\alpha\le\Tr[\psi_T^\alpha]$.
The last equality in~\eqref{eq:partial-holder} follows from the
Schmidt decompositions of $\psi_{TY}$ and $\eta^m_{TZ}$.

We claim that $\sum_m p_m f_\beta(\eta^m_Z)\le f_\beta(\tau_Z)$.
To see this, set $c_m\coloneqq f_\beta(\eta^m_Z)$ and
$c\coloneqq\sum_m p_m c_m$. Since $0<\beta<1$, concavity of
$X\mapsto\Tr[X^\beta]$ gives
\begin{equation}
 \Tr[(\tau_Z/c)^\beta]
 \ge \sum_m \frac{p_m c_m}{c}\Tr[(\eta^m_Z/c_m)^\beta]=1 .
\end{equation}
Indeed, $\tau_Z/c$ is the average of $\eta^m_Z/c_m$ with weights
$p_m c_m/c$. Trace concavity follows by working in an eigenbasis of
this average and applying scalar concavity to the diagonal entries,
first to the mixture and then to each spectral decomposition.
Taking the power $1/\beta$ proves the claim.

Combining~\eqref{eq:partial-conditional} and~\eqref{eq:partial-holder}
with the claim gives
\begin{align}
 1-e_n(\mathcal L,W)
 &\le f_\alpha(\theta_{CS}^{\otimes n}) f_\beta(\tau_Z)\\
 &=2^{-n\frac{\alpha-1}{\alpha} H_\alpha(CS)_\theta}
   2^{\frac{1-\beta}{\beta}[nH_\beta(S)_\theta+\logtwo K]} .
\end{align}
The equality follows from~\eqref{eq:partial-renyi} and multiplicativity
of the trace on tensor products. Since $(1-\beta)/\beta=(\alpha-1)/\alpha$,
we obtain~\eqref{eq:partial-converse}.
\end{proof}
\section{One squashing isometry for all input states}\label{app:minimax}
The optimization in~\eqref{eq:Esq-channel} allows us to choose an extension
after specifying the input state. For the simulation in~\eqref{eq:squash-rate},
we need to reverse this order. The key observation is that we can realize
an average of coherent informations by a single isometry.

Fix a dilation $U\colon A\to BE'$ of the channel $\cN\colon A\to B$.
For an input state $\sigma_A$ with purification $\phi_{RA}$, the state
vector $(I_R\otimes U)\ket\phi_{RA}$ purifies
$(\id_R\otimes\cN)(\phi_{RA})$. For every extension of the latter state
to $RBE$, we can purify the extension by adding a system $F$.
The two purifications of the same state on $RB$ are related by an
isometry $V\colon E'\to EF$, enlarging $F$ if needed
\cite[Theorem~5.1.1]{WildeBook}. Conversely, each such $V$ gives an
extension by discarding $F$. Thus for the channel $\cN_V$ in~\eqref{eq:squash-dilation},
\eqref{eq:squashed-merging-identity} and~\eqref{eq:squashing-channel-function} give
\begin{equation}\label{eq:squashing-channel-maxmin}
 \inf_V I_c(\sigma_A,\cN_V)
 =E_{\mathrm{sq}}(R;B)_{(\id_R\otimes\cN)(\phi_{RA})}
 \le E_{\mathrm{sq}}(\cN).
\end{equation}

Fix $\delta>0$. For each input state, choose an isometry $V$ with
$I_c(\sigma_A,\cN_V)<E_{\mathrm{sq}}(\cN)+\delta$.
By continuity of finite-dimensional entropy, the strict inequality
holds in a neighborhood of that state. Compactness of the state space
gives a finite subcover, with isometries $V_1,\ldots,V_m$. Thus
\begin{equation}\label{eq:squash-cover}
 \max_{\sigma_A}\min_{1\le j\le m}I_c(\sigma_A,\cN_{V_j})
 < E_{\mathrm{sq}}(\cN)+\delta.
\end{equation}
The maximum exists because the minimum of finitely many continuous
functions is continuous.

Let $p=(p_1,\ldots,p_m)$ range over probability distributions.
The average $\sum_jp_j I_c(\sigma_A,\cN_{V_j})$ is continuous, affine
in $p$, and concave in $\sigma_A$. Indeed, the state $\omega$ in
\eqref{eq:squashing-channel-function} depends linearly on $\sigma_A$,
and conditional entropy is concave~\cite[Section~12.6.2]{WildeBook}.
Both optimization domains are compact and convex. Sion's minimax
theorem~\cite[Theorem~3.4]{Sion58} therefore gives
\begin{align}
 \min_p\max_{\sigma_A}\sum_{j=1}^m p_j I_c(\sigma_A,\cN_{V_j})
 &=\max_{\sigma_A}\min_p\sum_{j=1}^m p_j I_c(\sigma_A,\cN_{V_j})\label{eq:squash-minimax}\\
 &=\max_{\sigma_A}\min_{1\le j\le m}I_c(\sigma_A,\cN_{V_j}).
\end{align}
For the last equality, a distribution concentrated on a minimizing
index attains the smallest average for each fixed input state.

Choose a minimizing distribution $p$ on the left of~\eqref{eq:squash-minimax}.
Embed the respective outputs of the $V_j$ into common spaces $E,F$
and introduce two registers $G,H$ of dimension $m$.
The isometry $V_p\colon E'\to (EG)(FH)$ is defined as
\begin{equation}\label{eq:flagged-squashing-isometry}
 V_p\ket v\coloneqq\sum_{j=1}^m\sqrt{p_j}\,(V_j\ket v)\ket j_G\ket j_H,
 \qquad \ket v\in E'.
\end{equation}
Orthogonality of the flags gives $V_p^\dagger V_p=\sum_j p_j I_{E'}=I_{E'}$.
Tracing out either flag removes the cross terms. In each conditional
entropy in~\eqref{eq:squashing-channel-function}, the conditioning
system retains the other flag. Let $\omega^j$ and $\omega^p$ denote
the states before symmetrization in~\eqref{eq:squashing-channel-function}
for the isometries $V_j$ and $V_p$, respectively. Then
\begin{align}
 H(B|EG)_{\omega^p}
 &=H(BEG)_{\omega^p}-H(EG)_{\omega^p}\\
 &=\sum_jp_j\big[H(BE)_{\omega^j}-H(E)_{\omega^j}\big],
\end{align}
because each entropy in the difference contains the same term $H(p)$.
The same calculation with $FH$ in place of $EG$ gives
\begin{equation}\label{eq:flagged-squashing-affine}
 I_c(\sigma_A,\cN_{V_p})=\sum_{j=1}^m p_j I_c(\sigma_A,\cN_{V_j}).
\end{equation}
Combining~\eqref{eq:squash-cover}, \eqref{eq:squash-minimax},
and~\eqref{eq:flagged-squashing-affine} proves the uniform bound
in~\eqref{eq:squash-rate}. The output dimensions of $V_p$ can depend on
$\delta$, but are fixed before the blocklength tends to infinity.
\section{Trace distance and asymptotics for pure states}\label{app:trace}
The coefficients $t_i$ in~\eqref{eq:trace-root} describe how often
Alice places label $i$ in the first block. First we use the minimizing
coefficients to find a test that every protocol must pass with limited
probability. We then randomize the first block to attain the resulting
bound.

\begin{proof}[Proof of \cref{thm:exact-trace}]
For $M=r$, the only feasible choice has $t_i=1$ for every $i$,
and the root is zero. Teleportation gives zero error. Suppose that
$M<r$. Write $\Delta_M$ for the set of feasible vectors in~\eqref{eq:trace-root}.
This compact set gives a minimum for every $z$ and continuity of $m_M$ in $z$. Evaluating at a minimizer for the smaller of two arguments proves strict decrease. Since $M<r$, at least one $t_i<1$ and all $\lambda_i$ are positive, so $m_M(0)>1$. Also $m_M(1/2)<1$ because $M>0$. Thus there is a unique $z_*$ with $m_M(z_*)=1$.

Where does the equation for the root come from? For a test vector
$\ket\chi=\sum_i x_i\ket{ii}$ of norm one, the largest possible
acceptance probability in~\eqref{eq:pure-fidelity-exact} is the
maximum over $t\in\Delta_M$ of $\sum_i(1+t_i)|x_i|^2/2$.
Indeed, putting unit weight on the $M$ largest $|x_i|^2$ attains it.
The diagonal matrix $(I+\operatorname{diag}(t))/2$ encodes a bound
on the acceptance probability. It need not be a state. Our construction
will reproduce its action on the optimal vector. A test with
advantage $z$ suggests looking for an eigenvector of
$\psi-(I+\operatorname{diag}(t))/2$ with eigenvalue $z$ on the
span of the vectors $\ket{ii}$. In coordinates this requires
\begin{equation}
 (1+2z+t_i)x_i=2\sqrt{\lambda_i}\langle\psi|\chi\rangle .
\end{equation}
Multiplying by $\sqrt{\lambda_i}/(1+2z+t_i)$, summing, and canceling a
nonzero overlap gives the sum in~\eqref{eq:trace-root} equal to one.
We next verify that a minimizer in that equation maximizes the
acceptance probability for the resulting test.

Let $t$ attain the minimum in~\eqref{eq:trace-root} at $z_*$. Identify the span of $\ket{ii}$ with $\mathbb C^r$. A normalized test vector in this subspace is defined as
\begin{equation}\label{eq:opt-trace-test}
 \ket\chi\coloneqq\sum_{i=1}^r x_i\ket{ii},\qquad
 x_i\coloneqq\frac{c\sqrt{\lambda_i}}{1+2z_*+t_i},
 \qquad c>0,\quad\sum_i x_i^2=1.
\end{equation}
The equation $m_M(z_*)=1$ gives $\langle\psi|\chi\rangle=c/2$. Substitution into each coordinate gives
\begin{equation}\label{eq:trace-eigen}
 \left(\psi-\frac{I_r+\operatorname{diag}(t)}{2}\right)\ket\chi=z_*\ket\chi .
\end{equation}
For each $u\in\Delta_M$, differentiate the sum in~\eqref{eq:trace-root} along $t+s(u-t)$ at $s=0$ from the right. Optimality of $t$ gives
\begin{equation}\label{eq:trace-optimality}
 0\le-\sum_i\frac{2\lambda_i(u_i-t_i)}{(1+2z_*+t_i)^2}
 =\frac{2}{c^2}\sum_i(t_i-u_i)x_i^2 .
\end{equation}
Thus $\sum_i t_ix_i^2$ is the largest weighted sum with weights in $\Delta_M$. This value is $p_M(\chi)$, since assigning unit weight to the $M$ largest $x_i^2$ maximizes the sum. By testing any feasible output $\sigma$ with $\{\chi,I-\chi\}$ and applying~\eqref{eq:pure-fidelity-exact}, we find
\begin{equation}\label{eq:trace-sdp-lower}
 \tfrac12\norm{\psi-\sigma}_1\ge
 \langle\chi|\psi|\chi\rangle-\frac{1+p_M(\chi)}2=z_*,
\end{equation}
where the equality follows from~\eqref{eq:trace-eigen}.

To attain this bound, decompose $t$ into a finite convex combination of indicator vectors of subsets $J$ of size $M$. Indeed, any nonintegral $t$ has at least two fractional coordinates since their sum is an integer. Increase one and decrease the other by equal amounts until a coordinate reaches zero or one. Do the same in the opposite direction. The original point lies between the endpoints, each with fewer fractional coordinates. Recursion gives the desired decomposition.

Alice samples $J$ with these probabilities and informs Bob. In~\eqref{eq:pure-opt-symmetric} she uses the vector $\ket\chi$ and places $J$ first, with first-block probability $q_J\coloneqq\sum_{i\in J}x_i^2$. Let $\Pi_J\coloneqq\sum_{i\in J}\proj{ii}$. Every subset with positive weight maximizes $q_J$, since the average attains the maximum $p_M(\chi)$. By~\eqref{eq:pure-opt-symmetric}, the component with environment
label zero and its overlap with $\ket\chi$ are
\begin{equation}
 \ket{v_J}\coloneqq\frac{(I+\Pi_J)\ket\chi}{\sqrt{2(1+q_J)}},
 \qquad \langle v_J|\chi\rangle=\sqrt{(1+q_J)/2}.
\end{equation}
Every other component has distinct labels on $A$ and $B$, since
the original block index on Bob's side has been replaced by zero.
These components are orthogonal to the Schmidt subspace. Thus the conditional output $\sigma_J$ satisfies
\begin{equation}\label{eq:trace-sdp-match}
 \sigma_J\ket\chi=\tfrac12(I+\Pi_J)\ket\chi,\qquad
 (\psi-\mathbb E_J[\sigma_J])\ket\chi=z_*\ket\chi .
\end{equation}
For the second equality, use $\mathbb E_J[\Pi_J]=\operatorname{diag}(t)$ on the Schmidt subspace and~\eqref{eq:trace-eigen}. The difference is traceless and nonpositive on the orthogonal complement of $\ket\psi$. If the eigenvectors with positive eigenvalues spanned a space of
dimension at least two, their span would contain a nonzero vector
orthogonal to $\ket\psi$, a contradiction. Thus $z_*$ is the sole positive
eigenvalue and equals half the trace norm of the difference. 

The projection test onto $\psi$ gives the lower bound in~\eqref{eq:pure-simple}
by~\eqref{eq:pure-fidelity-exact}. For the upper bound, choose $t_i=1$
for $i\le M$ and zero otherwise in~\eqref{eq:trace-root}. With
$p=p_M(\psi)$, the resulting objective is
\begin{equation}\label{eq:trace-block}
 a_z(p)\coloneqq\frac{p}{1+z}+\frac{2(1-p)}{1+2z}.
\end{equation}
Solving $a_z(p)=1$ gives $2z^2+z=1-p$.
Since $m_M(z)\le a_z(p)$ and both functions decrease, the nonnegative
root of this quadratic upper bounds the error.
\end{proof}

\subsection{Counting Schmidt labels}
To evaluate the one-shot cost for many copies, we compare
\eqref{eq:trace-root} with the simpler expression in~\eqref{eq:trace-block}.
The difference is small because moving weight into the first block
helps only in proportion to the probability of the added label.

\begin{proof}[Proof of \cref{thm:pure-asymptotics}]
Write $\mu_1\ge\cdots\ge\mu_{r^n}$ for the probabilities of all
length-$n$ strings of independent labels with distribution $\lambda$.
Set $\mu_{r^n+1}=0$. For $M\le r^n$ and $p=\sum_{i=1}^M\mu_i$, we have
\begin{equation}\label{eq:trace-small-loss}
 0\le a_z(p)-m_M(z)\le 2M\mu_{M+1},\qquad z\ge0 ,
\end{equation}
where $m_M$ uses the probabilities $\mu_i$.
Indeed, reducing $t_i$ below one on the first $M$ entries increases
their contribution. Increasing $t_i$ from zero on a later entry
decreases its contribution by
$2\mu_i t_i/[(1+2z)(1+2z+t_i)]\le2\mu_{M+1}t_i$.
The total weight is $M$, proving~\eqref{eq:trace-small-loss}.

If $V=0$, all positive Schmidt coefficients are equal, so
\eqref{eq:exact-cost} applies directly. Suppose that $V>0$. For
independent labels $I_1,\ldots,I_n$ with law $\lambda$, let
$Z_n\coloneqq-\sum_{j=1}^n\logtwo\lambda_{I_j}$. Since the alphabet
is finite, the third absolute moment is finite. By the
Berry--Esseen theorem~\cite{Berry41,Esseen42}, there is a constant
$C>0$ depending only on $\lambda$ such that
\begin{equation}\label{eq:trace-be}
 \sup_{s\in\mathbb R}\left|\Pr\{Z_n\le s\}-
 \Phi\!\left(\frac{s-nH}{\sqrt{nV}}\right)\right|\le C/\sqrt n .
\end{equation}
The normal density is bounded, so each interval $(s-1,s]$ has
probability at most $C'/\sqrt n$ under $Z_n$, for a constant $C'$
depending only on $\lambda$. The number $N_n(s)$ of strings of
probability at least $2^{-s}$ thus satisfies
\begin{align}
 N_n(s)&=\mathbb E[2^{Z_n}\mathbf 1\{Z_n\le s\}]\\
 &\le\sum_{k=0}^\infty 2^{s-k}\Pr\{s-k-1< Z_n\le s-k\}
 \le 2C'2^s/\sqrt n.\label{eq:trace-count}
\end{align}
The first equality holds because each counted string contributes one.
For $M<r^n$, take $s=-\logtwo\mu_{M+1}$. There are at least $M+1$
such strings, so $M\mu_{M+1}\le 2C'/\sqrt n$.

Set $u\coloneqq1-\eps-2\eps^2$. At $z=\eps$, the affine function
$a_\eps(p)$ equals one at $p=u$ and has slope
$-1/[(1+\eps)(1+2\eps)]$. Thus $p\ge u$ suffices for error at
most $\eps$. Conversely, $m_M(\eps)\le1$ requires
$p\ge u-C''/\sqrt n$ by~\eqref{eq:trace-small-loss}, with
$C''\coloneqq4C'(1+\eps)(1+2\eps)$.

Let $s_n\coloneqq nH+\sqrt{nV}\,\Phi^{-1}(u)$. There is a constant
$L>0$, independent of $n$, such that for all sufficiently large $n$,
\begin{equation}\label{eq:trace-shift}
 \Pr\{Z_n\le s_n+L\}\ge u,\qquad
 \Pr\{Z_n\le s_n-L\}\le u-(C''+1)/\sqrt n.
\end{equation}
Indeed, on a fixed neighborhood of $\Phi^{-1}(u)$ the normal density
has a positive lower bound $b$. Choose $bL/\sqrt V>C+C''+1$
and apply~\eqref{eq:trace-be} once $L/\sqrt{nV}$ lies within that
neighborhood of zero. Taking $M=N_n(s_n+L)$ suffices and costs at
most $s_n-\tfrac12\logtwo n+O(1)$ by~\eqref{eq:trace-count}.
Conversely, the largest $M$ probabilities sum to at most
$\Pr\{Z_n\le s_n-L\}+M2^{-s_n+L}$, since each remaining string
contributes at most $2^{-s_n+L}$. Thus $M\ge2^{s_n-L}/\sqrt n$
is necessary. This proves~\eqref{eq:pure-trace-second-order}.

For the exponent, let $M=M_n$ and $p=p_{M_n}(\psi^{\otimes n})$.
Rationalizing the upper bound in~\eqref{eq:pure-simple} gives
\begin{equation}\label{eq:trace-sandwich}
 \frac p3\le\frac{2p}{3+\sqrt{9-8p}}\le
 \tfrac12-e_{M_n}^{\ssr}(\psi^{\otimes n})\le\frac p2.
\end{equation}
It suffices to determine the exponent of $p$. Group strings by
their empirical distribution $q$. Each string in the group has
probability $2^{-n[H(q)+D(q\Vert\lambda)]}$, by multiplying its
letter probabilities. The number of strings in the group is
$n!/\prod_i(nq_i)!=2^{nH(q)+O(\logtwo(n+1))}$ by Stirling's
formula, uniformly in $q$ since $r$ is fixed. Keeping up to $M_n$
strings from this group thus captures mass
\begin{equation}
 2^{-n[D(q\Vert\lambda)+\max\{H(q)-R,0\}]+O(\logtwo(n+1))}.
\end{equation}
The largest group contribution lower bounds $p$. Summing all contributions
upper bounds $p$, with at most $(n+1)^r$ terms. Dividing the
negative logarithms by $n$ therefore gives the same limiting exponent.
Every distribution can be approximated by empirical distributions
with denominator $n$ by rounding the counts and distributing the
remainder. Continuity of the objective on the probability simplex
gives~\eqref{eq:pure-exponent}. The minimum is positive for $R<H$,
since vanishing relative entropy requires $q=\lambda$.
\end{proof}
\end{document}